\documentclass[11pt,a4paper]{article}
\usepackage{needspace}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,enumitem,booktabs,array}
\usepackage[hmargin=23mm,vmargin=22mm]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,bookmarksnumbered,linktoc=all]{hyperref}
\hypersetup{pdftitle={Fully dynamic edge connectivity in subpolynomial update time},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\out}{\operatorname{out}}
\newcommand{\dd}{\delta}
\newcommand{\EE}{\mathbb E}
\newcommand{\OO}{\widetilde O}
\setlist{leftmargin=*,itemsep=3pt,topsep=5pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\title{Fully dynamic edge connectivity in $n^{o(1)}$ update time}
\author{AI report\thanks{Prompters: 
Pavel Arkhipov (Institute of Science and Technology Austria; \texttt{pavel.arkhipov@ist.ac.at}),
Mara Grilnberger (University of Salzburg; \texttt{mara.grilnberger@plus.ac.at}),
Tijn de Vos (Institute of Algorithms and Theory, TU Graz; \texttt{tijn.devos@tugraz.at}).}}
\date{21 December 2026}
\begin{document}
\maketitle
\vspace{-1.2em}
\begin{abstract}
We propose an algorithm that reports the exact global minimum cut value of an undirected multigraph on $n$ vertices after each insertion or deletion of one edge.
The worst-case time per update, including the report, is $n^{o(1)}$.
All answers are correct with high probability over a polynomial sequence of updates fixed independently of the random choices (i.e., against an oblivious adversary).
The algorithm uses polynomial space and preprocessing time.

\end{abstract}

\paragraph{AI Statement.}
GPT-6.3 Astra developed the proposed proof of the subpolynomial bound and wrote this manuscript.
The mathematical contributions beyond the supplied earlier notes and the cited literature are due to AI.
Additional AI agents proofread the argument.
There is no complete human review or formal verification.
The manuscript is made public for scrutiny, correction, simplification, and further collaboration.

\bigskip
\pdfbookmark[1]{Contents}{contents}
{\small\tableofcontents}
\medskip
\noindent{\small For parallel review, see the dependency table in Section~\ref{sec_read} on page~\pageref{sec_read}.}
\clearpage

\Needspace{12\baselineskip}
\section{Introduction}\label{sec_intro}
We study edge connectivity in a dynamic graph, where edges may be inserted or deleted.
An edge insertion or deletion changes the size of every cut by at most one.
It can nevertheless change which cut is smallest.
The problem is to report the value of the new minimum cut after each update, before receiving the next one.

Let $G$ be an undirected multigraph.
We view $E(G)$ as a multiset of unordered pairs of vertices.
Throughout the paper, we count edges with multiplicity.
For example, if three parallel edges join $u$ and $v$, then a cut separating $u$ and $v$ counts all three edges.
For $A \subseteq V(G)$, let $\dd_G(A)$ be the multiset of edges with exactly one endpoint in $A$.
For $\varnothing \ne A \subsetneq V(G)$, the \emph{cut} with shores $A$ and $V(G) \setminus A$ has size $|\dd_G(A)|$.
We also call the size of the cut the \emph{cost} of the cut in $G$.
The global minimum cut value, or edge connectivity, is
\begin{equation}
              \lambda(G) = \min_{\varnothing \ne A \subsetneq V(G)} |\dd_G(A)|.
\end{equation}
We ignore loops.
In particular $\lambda(G) = 0$ exactly when $G$ is disconnected.

\Needspace{14\baselineskip}
\begin{theorem}\label{thm_main}
Let $G$ be an unweighted undirected multigraph on $n \ge 2$ fixed vertices, given initially by a list of $m_0$ edges.
Specify the total number of updates $U$ at initialization, where $m_0,U \le n^{O(1)}$.
There is a randomized algorithm that outputs $\lambda(G)$ after each insertion or deletion of one edge in $n^{o(1)}$ worst-case time.
It uses polynomial preprocessing time and space on a word RAM with $O(\log n)$-bit words.
For each fixed $c>0$ the parameters can be chosen so that for any sequence of at most $U$ updates independent of the random choices, all reports are correct with probability at least $1-n^{-c}$.
\end{theorem}

\paragraph{Informal overview.}
Suppose $G$ is connected.
The initial number of edges plus the update horizon bounds the number of edges that can be present at any time.
We try every power of two $\Lambda$ from $1$ up to this bound.
We call each such value of $\Lambda$ a \emph{scale}.
At each scale we sample edges of $G$ and use the sample to construct several spanning forests.
We complete each forest to a spanning tree using edges of a fixed star when necessary.
For each tree we take several independent samples of edges of $G$.
For each of these samples, add the sampled edges to the tree to obtain a graph $H$.
If an edge belongs to both the tree and the sample, it contributes two parallel edges to $H$.
We call the resulting connected graph $H$ a \emph{guide}.

We search each guide $H$ for cuts that cross at most two edges of $H$ and have both shores connected in $H$.
We measure the cost of each cut by the number of edges it crosses in $G$.
At the unique scale with $\Lambda \le \lambda(G) < 2\Lambda$, some minimum cut of $G$ meets both search conditions in at least one guide with high probability.
At scale $\Lambda$ we expect only $\ell^{O(1)}/\Lambda$ changes to each guide per input update, where $\ell = \lceil \log_2(2n) \rceil$.
Thus we can afford to spend about $\Lambda$ times as much time on a guide edit as on an input edit.

A \emph{cactus} is a connected graph in which each edge belongs to at most one simple cycle.
We partition the vertices of $H$ into sets called \emph{clusters}.
Inside each cluster of $H$ we represent the cuts of interest by a cactus.
We replace a long chain of bridges and cycles in the cactus by one edge, called a \emph{link}.
To compute the cost in $G$, we still have to choose where the cut crosses the chain.
If the cut separates the two attachment vertices of a cycle, we choose one crossing on each of the two arcs between these vertices.
Order the possible crossings along each arc.
For each pair of crossings, record the cost of the cut in a matrix.
The row specifies where the cut crosses the first arc and the column specifies where it crosses the second.
This cost matrix satisfies the Monge inequality~\eqref{eq_monge}.
We show how to shorten the guide repeatedly while keeping the choices inside earlier links implicit.

The difficulty is that deleting one edge of a long cycle can turn every remaining edge of the cycle into a bridge.
We choose the partition so that each cut crossing at most two edges inside a cluster has a shore with two properties.
The sum of the degrees in $H$ of the vertices on this shore is small.
Also, few edges of $H$ join this shore to vertices outside the cluster.
We call the degree sum the \emph{volume} of the shore in $H$.
The volume bounds the work inside the cluster.
The number of edges leaving the cluster bounds the number of changes sent to the next level.
At each level we multiply the number of incoming changes by the bound on the number of changes sent to the child.
The degree sum enters the cost only at the level where we inspect the cluster.

We schedule the rebuilding of the search structure for each guide according to the number of edits to the guide.
Rebuilding at regular intervals gives an amortized bound.
A random shift of the rebuilding times gives a bound on the expected work at each fixed input update.
We run several independent simulations of the algorithm, giving each simulation a fixed time budget per update \cite{bfh}.
With high probability, after each update at least one simulation has processed all updates so far.

\Needspace{13\baselineskip}
\subsection*{Related work}
\paragraph{Trees and cuts.}
Karger used random sampling and tree packings to find a minimum cut crossing at most two edges of a tree \cite{karger,karger_near}.
For faster static algorithms and the use of ordered pairs of tree edges see Mukhopadhyay and Nanongkai \cite{mn} and Gawrychowski, Mozes and Weimann \cite{gmw,gmwnote}.
The sparsification of Kawarabayashi and Thorup \cite{kt} led to a deterministic incremental algorithm of Goranci, Henzinger and Thorup \cite{ght} with polylogarithmic amortized insertion time on simple graphs.
Thorup and Karger \cite{tk} and Thorup \cite{thorup} developed dynamic tree packing algorithms for minimum cut.
The greedy packing bounds were sharpened by de Vos and Christiansen \cite{dvc}.
Our second sample can join the two components of a shore when the subgraph of the tree induced by that shore has two components.
The second sample also bounds the number of original edges crossing every cut relative to its size in the guide.

\paragraph{Small cuts and approximation.}
Jin, Sun and Thorup \cite{jst} obtained deterministic subpolynomial worst-case update time for exact minimum cut up to a threshold $(\log n)^{o(1)}$.
El-Hayek, Henzinger and Li obtained subpolynomial update time for $(1+o(1))$-approximation \cite{ehl25} and deterministic exact maintenance up to a threshold $2^{\Theta(\log^{3/4-\varepsilon} n)}$ for fixed small $\varepsilon>0$ \cite{ehl}.
Their use of local cuts and recursive contraction is particularly relevant here.
El-Hayek, Henzinger, Lolck and Zheng \cite[Theorem 1.1]{ehlz} gave a randomized algorithm for initially empty unweighted undirected multigraphs that works against an adaptive adversary with high probability.
If the minimum cut value stays at most $n^{o(1)}$ throughout the update sequence, the amortized update time is $n^{o(1)}$.
More generally, for any $\varepsilon > 0$, if the minimum cut value stays at most $n^\varepsilon$, the amortized update time is $n^{O(\sqrt{\varepsilon})}$.
The algorithm reports the current minimum cut value $\lambda(G)$ in constant time and lists the edges of a minimum cut in $O(\lambda(G))$ time.
We use boundary-linked expander decompositions and pruning \cite{sw,grst,cgl} on the guide, whose cut threshold is always two.

\paragraph{Arbitrary cut values.}
For simple graphs, Goranci et al.\ \cite{ghn} obtained $\OO(n)$ worst-case and $\OO(m^{30/31})$ amortized update bounds, where $m$ bounds the edge count and $\OO$ suppresses logarithmic factors.
De Vos and Christiansen \cite{dvc} gave an $\OO(m^{11/12})$ amortized bound.
For dynamic sparsification, contractions and tradeoffs between query and update times see \cite{adkkp,hkmr,kksimple}.
Kenneth-Mordoch and Krauthgamer \cite[Theorems 1.1--1.3]{kk} gave a randomized $\OO(n^{12/13})$ worst-case bound for simple graphs and a deterministic $\OO(n^{3/2})$ worst-case bound for multigraphs.
Their use of cuts crossing two tree edges is closely related to our starting point.
Our recursive problem allows changes to the guide itself and records the exact cost of choices hidden by each shortening.


\clearpage
\section{Two independent problems}\label{sec_reductions}
Recall that $m_0$ is the initial number of edges of $G$ and $U$ is the specified upper bound on the number of updates.
Thus $M = \max\{1,m_0 + U\}$ bounds the number of edges present at any time.
Write $\ell = \lceil\log_2(2n)\rceil$ and $Q_0 = 3n + M$.
We use $Q_0$ as an upper bound on the size of each guide.
Constants can depend on the polynomial bounds in Theorem~\ref{thm_main} and on the desired failure exponent.
Give each edge of $G$ a distinct name at initialization or insertion, even when other edges have the same endpoints.
The \emph{lifetime} of an edge starts at initialization or insertion and ends when the edge is deleted or the run ends.
If a deletion specifies only the endpoints, remove the most recently inserted edge still present with those endpoints.
For the initial edges, use their order in the input as the insertion order.
Thus the update sequence determines all edge lifetimes independently of the random samples.

A \emph{bond} of a connected graph is a cut whose two shores induce connected subgraphs.
For the two problems in this section, a guide $H$ is a connected auxiliary multigraph on the same vertex set as $G$.
We call these guides \emph{root guides} in the recursion of Section~\ref{sec_interface}.
The size of $H$ is $|V(H)| + |E(H)|$, counting parallel edges separately.
When $G$ is connected, we want some minimum cut of $G$ to be a bond crossing at most two edges of at least one guide.
Our second task is to search each guide separately, measuring cut costs in $G$.
The following two statements give the guarantees for these tasks.

\Needspace{10\baselineskip}
\begin{lemma}[Sampling]\label{lem_sample}
For each power of two $\Lambda$ with $1 \le \Lambda \le M$, one can maintain $\ell^{O(1)}$ connected guides $H$ on $V(G)$ of size at most $Q_0$.
The algorithm uses polynomial initialization time and space and takes $n^{o(1)}$ worst-case time per update of $G$ to maintain all the guides.
For any prescribed $a > 0$ and any update sequence as in Theorem~\ref{thm_main}, with probability at least $1 - n^{-a}$ the following statements hold initially and after every update.
\begin{enumerate}
\item If $\Lambda \le \lambda(G) < 2\Lambda$, some minimum cut of $G$ is a bond in some guide $H$ at scale $\Lambda$ and crosses at most two edges of $H$.
\item At every scale $\Lambda$, put $D = C\Lambda\ell$ for a sufficiently large integer $C$.
Every guide $H$ at this scale satisfies
\begin{equation}\label{eq_root_dom}
            |\dd_G(X)| \le D |\dd_H(X)|\qquad (X\subseteq V(G)).
\end{equation}
\end{enumerate}
Fix one of the maintained guides at scale $\Lambda$ and an input update $t$.
Let $r_t$ count the edge insertions and deletions in this guide caused by update $t$.
Then $\EE r_t \le \ell^{O(1)}/\Lambda$, where the expectation includes runs in which either of the preceding statements fails.
\end{lemma}

\Needspace{14\baselineskip}
\begin{theorem}[Searching a guide]\label{thm_guide}
Let $G$ and $H$ be unweighted undirected multigraphs on the same $n$ vertices.
We receive an initial pair $(G,H)$ followed by a sequence of batches.
A \emph{batch} consists of two lists of edge edits, one for $G$ and one for $H$.
The algorithm receives both lists together.
In batch $t$, let $r_t$ count the edits to $H$ and $w_t$ the edits to $G$.
Each edit inserts or deletes one edge.
Either or both lists may be empty.

Fix an integer $1 \le D \le n^{O(1)}$ for the whole sequence.
We impose the following conditions only at initialization and after each complete batch.
The guide $H$ must be connected and have size at most $Q_0 = 3n + M$, where $M$ is the bound on the number of edges from the beginning of this section.
For every $X \subseteq V(G)$ we require the following inequality, which is the cut bound~\eqref{eq_root_dom}.
\begin{equation*}
    |\dd_G(X)| \le D |\dd_H(X)|.
\end{equation*}
At initialization and after each batch, the algorithm must return a value $z$.
Every finite value $z$ must equal $|\dd_G(Y)|$ for some nonempty proper subset $Y$ of $V(G)$.
The value $+\infty$ is also allowed.
For every shore $X$ of a bond of $H$ with $|\dd_H(X)| \le 2$, we require $z \le |\dd_G(X)|$.

Assume the sizes of the graphs and the total length of the sequence are polynomial in $n$.
Both algorithms below meet these requirements on every sequence satisfying the hypotheses.
They use polynomial preprocessing time and space on the word RAM of Theorem~\ref{thm_main}.
Neither algorithm needs to know $D$.
Put $b_t = D r_t + w_t + 1$.
\begin{enumerate}
\item A deterministic algorithm takes at most $n^{o(1)}\sum_{t=1}^k b_t$ time after initialization on every prefix of $k$ batches.
\item A randomized algorithm takes expected time at most $n^{o(1)} b_t$ on each specified batch $t$ of a stream fixed independently of its random choices.
\end{enumerate}
\end{theorem}

In particular, if some minimum cut of $G$ is a bond in $H$ crossing at most two edges of $H$, the search must return $\lambda(G)$.
Indeed, that bond gives the upper bound $\lambda(G)$, and every finite answer is the cost of a cut of $G$.
This also explains why the search may consider additional cuts.

\Needspace{24\baselineskip}
\subsection{Plan for parallel review}\label{sec_read}
Lemma~\ref{lem_sample} is proved in Section~\ref{sec_sample}.
The proof of Theorem~\ref{thm_guide} starts with the recursive problem and a single proposition about processing batches in Section~\ref{sec_interface}.
Section~\ref{sec_grid} deduces both time bounds from that proposition.
The later sections prove the proposition.
The table lists the statements a reader can take as given when checking a particular part.
The section numbers are links.

\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{0.31\linewidth}p{0.31\linewidth}p{0.30\linewidth}@{}}
\toprule
Part to check & Inputs to take as given & Main point to verify \\
\midrule
Sampling, \S\ref{sec_sample} & Model in \S\ref{sec_intro} & A minimum cut is a bond of size at most two in some guide.\\
Rebuilding, \S\ref{sec_grid} & Proposition~\ref{prop_step} & The factor paid for a full scan stays at its own level.\\
Projection, \S\ref{sec_short} & Labels in \S\ref{sec_interface} & We preserve every required assignment with marks on both shores.\\
Costs, \S\ref{sec_cost} & Link descriptions in \S\ref{sec_short} & We can edit costs without listing all choices.\\
Partitions, \S\ref{sec_partition} & Parameters in \S\ref{sec_interface} & Removed vertices have few exterior incidences.\\
Changes, \S\ref{sec_center} & Shortening and Lemma~\ref{lem_prune} & A changing center need not be scanned.\\
Assembly, \S\ref{sec_assembly} & Statements in \S\S\ref{sec_short}--\ref{sec_center} & Few cost records are sent to the child.\\
Final simulation, \S\ref{sec_final} & Lemma~\ref{lem_sample} and Theorem~\ref{thm_guide} & A current correct replica exists at every report.\\
\bottomrule
\end{tabular}
\end{center}
Appendices~\ref{sec_flow} and~\ref{sec_static} detail the decomposition primitives.
The rest of the proof can be read using only their statements in Section~\ref{sec_partition}.

\subsection{From the two problems to the main theorem}\label{sec_final}
During preprocessing, initialize the sampling algorithm of Lemma~\ref{lem_sample} for each power of two $\Lambda$ between $1$ and $M$.
Initialize a separate search algorithm of Theorem~\ref{thm_guide} for each guide $H$ at each scale.
After an input update, send each search algorithm one batch containing the edit to $G$ and all edits to its guide $H$ caused by that update.
For example, an insertion into $G$ may leave the guide $H$ unchanged.
The batch for that guide then has $r_t = 0$ and $w_t = 1$.
In general $w_t \le 1$ for each search.
Maintain connectivity of $G$ separately.
For example, use the deterministic minimum spanning forest algorithm of \cite[Corollary 6.2]{cgl} on the simple graph with one edge for each pair of distinct vertices joined in $G$.
If $G$ is disconnected report zero.
Otherwise report the minimum of the search answers, using zero if they are all infinite.

Consider first a run in which every search finishes before the next update.
Let $\mathcal E$ be the simultaneous success event of Lemma~\ref{lem_sample}.
This event depends only on the samples.
On $\mathcal E$ every answer for $G$ is correct.
Indeed when $\lambda(G)>0$ there is a scale with $\Lambda\le\lambda(G)<2\Lambda$ since $\lambda(G)\le M$.
The guide in the first part of Lemma~\ref{lem_sample} gives an answer at most $\lambda(G)$ and every finite answer is at least $\lambda(G)$.

We also need a time bound for runs in which sampling fails.
Every guide $H$ is connected, so every nonempty proper shore crosses at least one edge of $H$.
Since $G$ has at most $M$ edges,~\eqref{eq_root_dom} always holds with $D = M$.
For the analysis of a guide $H$ at scale $\Lambda$, use $D_H = C\Lambda\ell$ on $\mathcal E$ and $D_H = M$ otherwise.
Write $r_{H,t}$ for the number of edits to $H$ at update $t$.
We can send just the names of the edges that leave $H$ and the names and endpoints of the edges that enter $H$, so $r_{H,t}\le 2Q_0$.
For each fixed $t$,
\begin{equation}\label{eq_rate}
     \EE[D_H r_{H,t}] \le C\Lambda\ell\,\EE r_{H,t}
              + 2 M Q_0\Pr(\mathcal E^c) \le \ell^{O(1)}
\end{equation}
by choosing $a$ large enough.
This uses the unconditional probability of sampling an edge, including when that edge is deleted.

\paragraph{First, an amortized bound.}
Write $W_t$ for the combined work of the searches at input update $t$, excluding initialization.
The sampler and connectivity structure run separately in $n^{o(1)}$ worst-case time per update.
Use the deterministic search of Theorem~\ref{thm_guide} and sum over all guides.
For every $k\le U$ we have
\begin{equation}\label{eq_prefix}
 \EE\left[\sum_{t=1}^k W_t\right]
 \ \le\ n^{o(1)} \sum_H \sum_{t=1}^k \bigl(\EE[D_H r_{H,t}]+2\bigr)
 \ \le\ k n^{o(1)}.
\end{equation}
The saving comes from~\eqref{eq_rate}, where the factor $\Lambda$ cancels the denominator in $\EE r_{H,t}$.

\paragraph{Next, one specified update.}
Use the randomized search of Theorem~\ref{thm_guide}.
First fix all sampling decisions, including the decisions for future insertions.
This fixes the batch sequence for each guide independently of the random choices of its search algorithm.
Apply the second part of Theorem~\ref{thm_guide} to each such sequence, then average over the samples.
For each fixed $t$ this gives
\begin{equation}\label{eq_service}
    \EE W_t \le n^{o(1)}
       \sum_H \bigl(\EE[D_H r_{H,t}]+2\bigr) \le B_0,\qquad B_0=n^{o(1)} .
\end{equation}
The bound $B_0$ can be taken uniformly over the input and $t$.
For example $2^{\lceil\ell^{15/16}\rceil}$ suffices for large $n$ by Section~\ref{sec_grid}.
Equation~\eqref{eq_prefix} alone would allow a fixed update to be very expensive.

\paragraph{Worst-case time.}
Use the simulation of Bernstein, Forster and Henzinger \cite[Theorem 2.1]{bfh}.
We give the argument for the form~\eqref{eq_service}.
Take independent replicas of the whole randomized computation, each with its own samples and search randomness.
Complete their initialization before the first update.
Each replica maintains its samplers and connectivity structure at every update.
For each replica, keep a queue of input updates and the corresponding guide edits that its searches still have to process.
At each update give each replica $K B_0 \lceil\log_2(2 + U)\rceil$ elementary steps to process its queue in chronological order, stopping early only if the queue empties.
Here $K$ is a sufficiently large constant.
Pause and resume computations as needed.

A replica is \emph{current} at $t$ if its queue is empty after it has used its budget for update $t$ or finished early.
Suppose the replica is behind at $t$.
Let $h$ be the number of updates since its queue was last empty, counting update $t$.
The searches needed more than $h K B_0 \lceil\log_2(2 + U)\rceil$ steps for these $h$ updates.
Extend this suffix backwards to length $2^{\lceil\log_2 h\rceil}$, stopping at the beginning of the sequence if necessary.
For each possible enlarged length the expected work is bounded by the length times $B_0$.
The original suffix had at least half the enlarged length.
Markov's inequality and a union bound over the lengths give
\begin{equation}
          \Pr(\text{the replica is behind at }t) \le 1/4 .
\end{equation}
This needs no independence between updates.
Use $O((c+1)\ell)$ independent replicas, with the constant also depending on the polynomial horizon.
By a union bound, with probability at least $1-n^{-c}/2$ there is at least one current replica at each report.
The replica may vary from one report to the next.
Choose the sampling failure exponent $a$ so that with probability at least $1 - n^{-c}/2$, $\mathcal E$ holds in every replica throughout its full run.
Report the answer of any current replica, using zero if every replica is behind.
The work bound holds on every run.

All search streams are valid even on the failure event by the observation preceding~\eqref{eq_rate}.
This proves Theorem~\ref{thm_main} subject to Lemma~\ref{lem_sample} and Theorem~\ref{thm_guide}.

\clearpage
\section{Sampling the guides}\label{sec_sample}
We prove Lemma~\ref{lem_sample}.
The construction combines cut sampling \cite{karger} and greedy tree packings \cite{tk,thorup}. 
Fix a power of two $\Lambda$ between $1$ and the edge bound $M$.
We call the scale $\Lambda$ \emph{active} when $\Lambda \le \lambda(G) < 2\Lambda$.
If $G$ is connected, the active scale is the largest power of two at most $\lambda(G)$.
Initialize the construction at every scale and maintain it after each update, including updates that disconnect $G$.

\subsection{The first sample and the trees}
At initialization, decide which edges of $G$ to retain.
At each insertion, decide whether to retain the new edge.
Make these decisions independently and keep each decision until the corresponding deletion.
We retain each edge with probability
\begin{equation}
                    p = \min\{1,C_1\ell/\Lambda\}
\end{equation}
for a large integer $C_1$.
Let $C_2$ be a positive integer to be chosen below.
From the retained edges construct $k = C_2\ell^2$ forests in order.
To construct forest $i$, give each retained edge the \emph{load} equal to the number of forests among the first $i - 1$ that contain this edge.
Compute a minimum spanning forest using the loads as weights, breaking ties by edge name.
Fix a star on $V(G)$ and an order on its edges.
In that order, add each star edge whose endpoints are still in different components of the forest.
The resulting tree spans $V(G)$ even if the retained graph is disconnected.

We verify that at any fixed time at the active scale a prescribed minimum cut of $G$ crosses at most two edges of some tree, with sufficiently high probability.
If $p<1$, then $p\lambda(G)\ge C_1\ell$.
By Karger's sampling theorem \cite[Corollary 2.4]{karger}, simultaneously every cut of $G$ retains between $15/16$ and $17/16$ of its expected number of edges, with failure probability $n^{-\Omega(C_1)}$.
For $p=1$ the same conclusion is deterministic.
On this event the retained graph is connected and its minimum cut value $\mu$ satisfies $15p\lambda(G)/16 \le \mu \le 17p\lambda(G)/16$.
Each greedy forest is therefore already a spanning tree.
In particular $\mu=O(\ell)$, including when $p=1$.

We recall the packing calculation \cite[Lemmas 3 and 5]{thorup}, which uses the spanning-tree packing theorem \cite{nash,tutte} and multiplicative weights \cite{pst,young}.
There is a distribution on spanning trees of the retained graph in which each retained edge belongs to a random tree with probability at most $2/\mu$.
Indeed double all edges.
Every partition into $j\ge 2$ parts has at least $j\mu$ edges between parts in the doubled graph.
Pack $\mu$ edge-disjoint spanning trees there and choose one uniformly, forgetting the doubling.

For a current load vector $L$ consider the sum $\Phi=\sum_e(17/16)^{L_e}$ over all retained edges.
By Kruskal's algorithm, the next greedy tree also minimizes the sum of these exponential weights, since their order is unchanged.
By comparison with the distribution, the weights on the tree sum to at most $2\Phi/\mu$.
Thus the potential increases by at most $\Phi/(8\mu)$.
These exponential weights occur only in the analysis.
After $k$ trees, $(17/16)^{\max_e L_e}\le M\exp(k/(8\mu))$.
Choose $C_2$ so that $k\ge 128\mu\ln(2+M)$ whenever the sampling estimates hold.
It follows that
\begin{equation}
                  \frac{\max_e L_e}{k}
               \le \frac{1/128+1/8}{\mu\ln(17/16)}
               < \frac{2.2}{\mu}.
\end{equation}
The average number of edges of a greedy tree crossing the prescribed cut is the sum of $L_e/k$ over the retained edges $e$ crossing the cut \cite{karger_near}.
At most $17p\lambda(G)/16$ such edges remain.
Since $\mu \ge 15p\lambda(G)/16$, the average is less than $2.2 \cdot 17/15 < 3$.
Thus some completed tree $T$ crosses the prescribed cut once or twice.

\subsection{The second sample}
For each of the $k$ tree indices, run $C_3\ell$ independent trials, where $C_3$ is a sufficiently large integer.
Each trial maintains one guide throughout the update sequence.
Fix a tree index $i$ and one trial at that index.
Write $T$ for the current completed tree at index $i$.
When an edge $e$ of $G$ begins its lifetime, include $e$ in a graph $J$ with probability $1/(2\Lambda)$.
Make these decisions independently for all edges and independently of the first sample.
Keep each decision until deletion, even when $T$ changes.

Form the guide $H$ by adding the edges of $J$ to $T$.
Name each edge of $H$ by its origin ($T$ or $J$) and its name in that graph.
If the same edge of $G$ belongs to both $T$ and $J$, it contributes two parallel edges to $H$.
More generally, for each pair of vertices the multiplicity in $H$ is the sum of the multiplicities in $T$ and $J$.
Thus $|V(H)| + |E(H)| \le n + (n - 1) + M \le Q_0$.

Fix the prescribed minimum cut at an active scale and condition on the first sample.
Choose a completed tree $T$ that crosses the cut once or twice, as established above.
Consider one trial at the index of $T$.
The probability that $J$ misses the cut is at least $(1-1/(2\Lambda))^{2\Lambda}\ge 1/4$.
If there is just one tree crossing, both shores are already connected in $T$.
If there are two, deleting those two tree edges gives three components.
Contract each of the three components to a vertex and put back the two deleted tree edges.
The resulting graph is a path.
Let $A$ and $B$ be the vertex sets of the components at the two ends of this path.
Then $A \cup B$ is one shore of the prescribed cut.
Write $E_G(A,B)$ for the edges of $G$ joining $A$ to $B$.
Since both $A$ and $B$ are nonempty proper subsets of $V(G)$,
\begin{equation}
        2|E_G(A,B)| = |\dd_G(A)|+|\dd_G(B)|-|\dd_G(A\cup B)|\ge\lambda(G).
\end{equation}
With probability at least $1 - \exp(-1/4)$, the sample $J$ contains an edge between $A$ and $B$.
This event is independent of the event that $J$ misses the prescribed cut, since the two events concern disjoint sets of edges.
When both events occur, both shores are connected in $H$ and exactly two edges of $H$ cross the cut.
In particular, if all edges joining $A$ to $B$ are parallel, each of these edges still has an independent chance of joining $J$.

We also need~\eqref{eq_root_dom} when the scale is inactive.
Condition on $T$ at a fixed time.
For $i \ge 1$ there are at most $2\binom{n-1}{i}$ shores $X$ with $|\dd_T(X)| = i$.
Indeed, specifying the $i$ crossing edges and whether a fixed vertex belongs to $X$ determines membership in $X$ along every path from that vertex in $T$.
Fix such an $X$ and write $g = |\dd_G(X)|$.
If $g \le D i$, then $T$ alone gives the required bound for $X$.
Otherwise the expected number of crossings in $J$ is $g/(2\Lambda) > C i\ell/2$.
A Chernoff bound gives at least $g/(4\Lambda)$ crossings in $J$ except with probability $n^{-\Omega(Ci)}$.
Since $D \ge 4\Lambda$, these crossings suffice for~\eqref{eq_root_dom}.
Sum over $i$, and take a union bound over the guides and times.
For coverage choose one prescribed minimum cut at each connected time independently of all samples.
The repeated trials and the first-sample bound give the first part of the lemma by another union bound.
All constants can be chosen for the stated polynomial horizon and failure exponent.

\subsection{Changes in the packing}
Use the deterministic worst-case $n^{o(1)}$ minimum spanning forest algorithm of Chuzhoy et al.\ \cite[Corollary 6.2 and Section 6.2]{cgl}, based on \cite{nsw}.
We use the version reporting the identities of the edges entering and leaving the forest \cite[Section 1]{nsw}.
At step $i$ of the packing the key of a retained edge is the pair consisting of its load and its name, in lexicographic order.
For each endpoint pair, store the parallel edges in order of this key.
Give the spanning forest algorithm only the first edge of each list, since Kruskal's algorithm skips every later edge of the same list.
A key change takes a deletion and an insertion.
Maintain the load of each parallel edge separately.
For related dynamic forest bounds see \cite{hdt,mpy}.

Here is the prefix argument for greedy packings \cite{tk,thorup,dvc}.
Include star edges in the occurrence counts for this argument, with priority independent of load.
Fix the multigraph and let $T(L)$ be the next completed tree for the input loads $L$.
The output load of edge $e$ is $L_e + \mathbf 1_{\{e \in T(L)\}}$.
We claim that increasing any input load cannot decrease any output load.
It suffices to increase the load of one edge by one.
If the edge belongs to the star, the order is unchanged.
Otherwise only the edge whose load increased can leave the tree, and its load increase compensates for its lost occurrence.

Suppose we insert one edge into the retained graph.
With the old loads fixed, the new edge displaces at most one old edge and can only decrease the output loads of old edges.
Apply the monotonicity just proved on the graph after the insertion.
By induction on $i$, each old edge occurs at most as often in the first $i$ new trees as in the first $i$ old trees.
Both sequences contain $i(n-1)$ edge occurrences in their first $i$ trees.
Thus the total decrease in the loads of old edges equals the load of the inserted edge, which is at most $i$.
Deletion reverses this comparison.
Hence the forest at step $i+1$ receives $O(i+1)$ edits.
One can propagate the list of differences, combining repeated changes to the same edge before going to the next step.
Each elementary edit makes at most one exchange.
The packing therefore costs only $\ell^{O(1)}$ forest operations per sampled update.

Fix the sequence of input updates and a time $t$.
The insertion order and deletion rule of Section~\ref{sec_reductions} determine which edge $e$ of $G$ is inserted or deleted at time $t$.
The probability that $e$ belongs to the first sample during its lifetime is $p$.
For any one trial, the probability that $e$ belongs to $J$ is $1/(2\Lambda)$.
These probabilities apply also to deletions because we take the expectation over the whole run.
Summing the expected changes to the completed tree and to $J$ gives $\EE r_t \le \ell^{O(1)}/\Lambda$ for each guide.
Even if the edge belongs to every sample, updating all guides takes $n^{o(1)}$ time.
All sampling probabilities are dyadic.
This completes the proof of Lemma~\ref{lem_sample}.

\clearpage
\section{The recursive problem and the batch bounds}\label{sec_interface}
We solve the search problem of Theorem~\ref{thm_guide} recursively.
At depth zero, called the \emph{root}, the guide has the same vertices as $G$.
At each subsequent depth we search a smaller guide, called the \emph{child} of the preceding guide.
A child edge may represent a whole chain of edges in its parent.
Even after we replace the chain by one edge, the position of a cut along the chain can affect its cost in $G$.
We now specify how to represent these choices and what answer each level must return.

\subsection{Points and labels}
We call a vertex of $G$ a \emph{point}, and an edge of the current guide $H$ a \emph{link}.
The guide is connected, may have parallel links and has no loops.
When we speak of a point in a link, we mean a vertex of $G$ represented in the interior of that link.
Write $\bar H$ for the graph obtained by subdividing each link once.
The \emph{items} are the vertices of $\bar H$, one for each vertex and one for the interior of each link of $H$.
We refer to the edges of $\bar H$ as incidences, one for each end of a link of $H$.
For example, a guide consisting of a single link with two distinct endpoints has three items and two incidences.
Assign each point to exactly one item.
The \emph{bucket} of an item is the set of points assigned to it.
Each vertex bucket is nonempty.
The interior bucket of a link may be empty.
Even in this case the interior item has its own name.
For a set $I$ of items let $P(I)$ be the union of their buckets.
We use the invariant
\begin{equation}\label{eq_dom}
               |\dd_G(P(I))| \le D |\dd_{\bar H}(I)|
                              \qquad (I\subseteq V(\bar H)).
\end{equation}
At the root, put each point at its own vertex and leave the interiors empty.
To check~\eqref{eq_dom} at the root, fix a set $I$ of items.
Every link with exactly one endpoint in $P(I)$ gives at least one incidence crossing $I$, whichever side contains the interior item.
Now apply~\eqref{eq_root_dom} to $P(I)$.

Choose a reference direction for each link so that we can distinguish its first and second endpoints.
Label each vertex of $H$ zero or one, using both labels.
A point in a vertex bucket takes the label of that vertex.
If a link has equal end labels, all points of its interior have the common label.
Suppose the first endpoint has label zero and the second has label one.
The description of the link gives two families of assignments of labels to the points in its interior.
\begin{enumerate}
\item The \emph{first family} is an ordered list.
For each interior point the indices giving label one form a prefix, possibly empty or full.
\item The \emph{second family} contains the first family.
The second family need not be ordered.
\end{enumerate}
If the endpoint labels in the reference direction are $1,0$, replace each label $b$ in each assignment by $1 - b$.
Also reverse the order of the first list, so that the indices giving each point label one still form a prefix.
We take the minimum over an empty family to be $+\infty$.
At the root every link interior is empty.
Both families then contain exactly one assignment, the empty assignment.
Section~\ref{sec_short} constructs the two families when a chain of links is replaced by one child link.

\paragraph{The answer required at this level.}
A \emph{required bond} is a bond of $H$ crossing one or two links.
Recall that both shores of a bond induce connected subgraphs of $H$.
Give label zero to all vertices on one shore and label one to all vertices on the other shore.
The following choices, together with the rules for vertex buckets and links with equally labeled ends, give the \emph{required assignments} of labels to all points for this bond.
\begin{itemize}
\item If the bond crosses one link, take every assignment in the second family of that link.
\item If the bond crosses two links, take every pair of assignments from their first families, one assignment per link.
\end{itemize}
The cost of an assignment is the number of edges of $G$ whose endpoints have different labels.
The answer must be at most the cost of each required assignment over all required bonds.
Every finite answer must itself be the cost of a cut of $G$ with two nonempty shores.
If there is no required assignment, for instance when $H$ has one vertex, the algorithm may return $+\infty$.
At the root the vertex labels determine all point labels, so these requirements agree with Theorem~\ref{thm_guide}.

\subsection{Cost data and batches}\label{sec_batches}
Store one explicit record for each edge of $G$ whose endpoints belong to different buckets.
The record contains the edge name and an \emph{address} for each endpoint.
The address identifies the item containing the endpoint.
For a point in a link interior the address also specifies the position needed to recover the point's label for a given assignment.
By summing~\eqref{eq_dom} over singletons, the list contains at most $2D|E(H)|$ records.
At most $2D$ records meet any single link interior.
Edges within a vertex bucket have zero cost for all choices.
The \emph{internal cost} of an assignment on a link counts the edges of $G$ with both endpoints in the link interior and with different endpoint labels.
For some queries we also specify a list of \emph{pins}.
A pin $(x,b)$ on an interior point $x$ adds one to the cost if the label of $x$ differs from $b \in \{0,1\}$, and zero otherwise.
For example, an edge from $x$ to a point of known label $b$ contributes exactly this cost.

For each link we support the following operations.
\begin{itemize}
\item Read the length of the ordered list of the first family.
For a given interior point, read the number of initial assignments that give it label one.
Call this number the \emph{prefix endpoint} of the point, using zero for an empty prefix.
Given an interval of indices, find the minimum internal cost over all assignments with indices in the interval.
\item Find the minimum, over the second family, of the internal cost plus the sum of the pin costs.
\item Make a private copy of the cost structure without pins.
Add or remove one pin in a private copy.
\item Insert or delete one edge of $G$ internal to the link in the cost structures, including in a private copy with pins.
\end{itemize}
We store the cost data in persistent trees.
A \emph{root pointer} identifies a version of such a tree.
A private copy initially shares the root pointer of the unpinned version.
An edit to the private copy creates a new version.
At recursion depth $j$, counting the initial guide as depth zero, each operation takes $\ell^{O(j+1)}$ time by Section~\ref{sec_cost}.

Recall that the search algorithm receives all edits in a batch together and returns one answer after processing them.
At the root, edits to $H$ change the guide and edits to $G$ change cut costs.
At deeper levels the guide may also gain or lose vertices, and an edge of $G$ may change its representation.
We count $r$ \emph{structural changes} and $w$ \emph{cost changes} in a batch at the current level.
\begin{itemize}
\item Inserting or deleting a vertex or link is a structural change.
Replace a link by deletion and insertion whenever its endpoints change or the description of its choices changes.
Give each new lifetime a fresh name.
A new link is supplied with pointers to its final cost structures.
\item A cost change edits the explicit edge list or edits one internal edge of a surviving link.
An address change uses a deletion at the old addresses and an insertion at the new addresses.
This applies also to an internal edge of a surviving link even if only its contribution to an aggregate is stored.
For each surviving link whose internal costs change, supply the root pointers of the unpinned versions before and after the batch.
Also supply the individual internal insertions and deletions so that the algorithm can update its private copies.
For all other surviving links the algorithm can reuse the old root pointers.
\end{itemize}
The specification applies to the states immediately before and after the batch.
A surviving link keeps its structural positions, their order and the rules that assign labels to them.
A vertex position can keep its name even when its set of points changes.
All points at that position receive the same label, so an address at this level needs only the name of the vertex position.
Every cost record that changes its address or becomes explicit or ceases to be explicit must be updated.
Finer addresses are kept at the level where they are needed.
Keep both states available until old records have been removed.
For example, if an old edge becomes internal to a new link, delete its old explicit record and use it in the construction of the new link, whose final root already includes it.

\subsection{The interface between two levels}
At depth $j$, the input consists of the current guide $H$, its assignments and the cost data of Section~\ref{sec_batches}.
When the guide is large, we search for cuts with a small connected shore at this depth.
We use the child to search for the remaining required assignments.
We use $S$ to bound the work of inspecting a small region of $H$ and $R$ to bound the changes to the child.
The parameters $\psi$ and $h$ determine how often we rebuild the child and how many times we can refine its description between rebuilds.
Recall $\ell = \lceil\log_2(2n)\rceil$ and the initial guide size bound $Q_0 = 3n + M$.
Set
\begin{equation}\label{eq_parameters}
  S = 2^{\lceil \ell^{7/8}\rceil},\qquad
  R = 2^{\lceil \ell^{3/4}\rceil},\qquad
  \psi = 2^{\lceil \sqrt{\ell}\rceil},\qquad
  h = \lceil\log_\psi Q_0\rceil .
\end{equation}
These parameters are common to all levels.
We give estimates for sufficiently large $n$, handling bounded exceptional sizes directly.
Use a fixed size bound $Q \le Q_0$ on this guide for the entire stream.
The following proposition gives all the information about shortening needed in Section~\ref{sec_grid}.

We store the structure of the child separately from the costs of cuts in $G$.
A \emph{snapshot} describes the vertices and links of the child and specifies which child item contains each item of $H$.
A snapshot also records the order of the positions inside each child link.
The numerical costs are stored separately, so a change to the cost of an assignment alone leaves the snapshot valid.

A list of snapshots starts with a full construction at the end of a chosen batch, possibly at initialization.
A \emph{refinement} constructs a new snapshot from the last snapshot on the list.
It uses all structural edits between the two batch ends as a single batch.
The \emph{length} of the refinement is the number of these edits.
We allow at most $h$ refinements of total length at most $Q/S$ after a full construction.
We may save a prefix of the list and later replace the refinements following that prefix.
For example, two successive refinements of lengths $v_1$ and $v_2$ can be replaced by one refinement of length $v_1 + v_2$.

\Needspace{26\baselineskip}
\begin{proposition}[One level]\label{prop_step}
Fix a guide at depth $j$ obtained by recursion from Theorem~\ref{thm_guide}.
Let $Q$ bound its size, let $D$ satisfy~\eqref{eq_dom}, and let $r$ and $w$ count the structural and cost changes in the incoming batch.
The following constructions are deterministic.
All choices at this level can be made without information from the computation at deeper levels.
The time at this level excludes the time of processing the transmitted batch at the child.
The initial local cost structures and the initial child data can be constructed in polynomial time.
\begin{enumerate}
\item If $Q\le S^3$, we can answer directly in time $S^{O(1)}\ell^{O(j+1)}(Dr+w+1)$ per batch after polynomial initialization.
\item If $Q>S^3$, every snapshot has a connected child of size at most $R^{O(1)}Q/S\le Q/\sqrt S$ and parameter $2D$ in~\eqref{eq_dom}.
Taking the minimum of one local answer and the child's answer suffices.
A full structural construction costs $S^{O(1)}Q$ time.
A refinement of length $v>0$ costs $S^{O(1)}v$, including recording its changes for reversal.
\item Consider the current and next batch ends.
Suppose the old and new lists of snapshots have a common initial construction and a common prefix, possibly with no common refinements.
Let $u$ be the sum of the lengths of the refinements undone and made after that prefix, so $u\ge r$.
Let $r'$ and $w'$ count the structural and cost changes in the single batch sent to the child.
The local work and these two counts satisfy
\begin{align}
  \text{work} &\le S^{O(1)}\ell^{O(j+1)}(D u+w+1), \label{eq_work}\\
  r' &\le R^{O(1)}u, \qquad
  w' \le R^{O(1)}D u + O(w). \label{eq_pass}
\end{align}
For a cost-only batch with no snapshot changes take $u=0$.
\item If the entire list is replaced, use $Q+r$ for $u$ in~\eqref{eq_work}, and $Q/S$ for $u$ in~\eqref{eq_pass}.
This also transmits just one batch to the same child instance.
\end{enumerate}
\end{proposition}

Informally, one structural edit may require us to inspect $S^{O(1)}$ items at the present level.
The next level receives at most $R^{O(1)}$ structural edits per unit of refinement length.
The distinction matters because the bound on the number of edits passed to the child is multiplied over all levels.
Section~\ref{sec_assembly} proves Proposition~\ref{prop_step} using Sections~\ref{sec_short}--\ref{sec_center}.

\Needspace{12\baselineskip}
\section{Amortization and random shifts}\label{sec_grid}
We prove Theorem~\ref{thm_guide} from Proposition~\ref{prop_step}.
The only difference between the two algorithms is the choice of rebuilding times.
The use of several nested time scales is related to the expander hierarchy construction in \cite[Sections 7 and 8]{grst}.

\subsection{Which snapshots to keep}
At depth $j$ with $Q>S^3$ use the next size bound $\lceil Q/\sqrt S\rceil$.
The number of nonterminal levels is at most
\begin{equation}\label{eq_depth}
                     d = O(\log Q_0/\log S) = O(\ell^{1/8}).
\end{equation}
At each depth we process one batch per report of the original search problem.
A batch with no edits still produces a report.
We construct all recursive instances from scratch at initialization.
Subsequent rebuilds change the input of an existing child by one batch.

At the current depth the time coordinate $x$ is the cumulative number of structural edits.
The initial coordinate is zero.
Call the value of $x$ just after a batch with at least one structural edit a \emph{structural batch end}.
We also include zero among the structural batch ends.
Index the history of the guide by these coordinates.
Consecutive batches that change only costs thus require no new coordinate.
A persistent dictionary of adjacency lists lets us read the guide at any stored coordinate.
Its maintenance takes $O((r+1)\ell^{O(1)})$ per input batch at this level.

Use the spacings $P,P/\psi,\ldots,1$ where
\begin{equation}\label{eq_period}
             P = \psi^{\lfloor\log_\psi(Q/S)\rfloor},
             \qquad Q/(S\psi) < P \le Q/S .
\end{equation}
Choose one integer shift $z$ with $0 \le z < P$ and use this shift for every spacing $L$ at this depth.
For each spacing $L$, find the largest point of $z + L\mathbb Z$ at most $x$.
If this point is negative, replace it by zero.
Round the resulting point \emph{up} to the first structural batch end at or after it.
Call this batch end $x_L$.
The grids are nested and the coordinate $x$ itself is available, so
\begin{equation}
             0\le x_P\le x_{P/\psi}\le\cdots\le x_1=x,
                     \qquad x-x_L<L .
\end{equation}
Make a full construction at $x_P$ and one refinement for each successive pair of distinct coordinates.
There are at most $h$ refinements and their lengths sum to less than $P$.
This is a permitted list in Proposition~\ref{prop_step}.

Suppose a batch advances $x$ to $y=x+r$ with $r>0$.
Let $L$ be the largest spacing with a grid point in $(x,y]$.
For $L=P$ replace the entire list.
For $L<P$ the prefix through spacing $\psi L$ is unchanged.
Undo the remaining refinements and construct their replacements from that common snapshot.
Since the common coordinate is less than $\psi L$ behind $y$, the two suffixes have total length
\begin{equation}\label{eq_suffix}
                       r\le u<2\psi L .
\end{equation}
Rounding up ensures this bound even if a single earlier batch crossed many grid points.
When $r=0$ the list stays unchanged.

\paragraph{Example.}
Take $\psi=4$, $P=16$, $z=2$ and batch ends $0,3,7,8,11$.
At $x=8$ the three coordinates are $3,7,8$.
At $y=11$ they are $3,11,11$.
The full construction at $3$ stays in place.
Undo the refinement of length $1$ from $7$ to $8$ and then the refinement of length $4$ from $3$ to $7$.
Make one refinement from $3$ to $11$.
The child receives a single batch describing the difference between the states at $8$ and $11$.
The child never processes the intermediate states visited while undoing the refinements.

\subsection{Amortized work with fixed rebuilding times}
Set $z=0$ at every depth.
Fix any prefix of $k$ batches at one depth and put $X=\sum_{t=1}^k r_t$.
For spacing $L$ at most $\lfloor X/L\rfloor$ of the batch intervals contain a positive multiple of $L$, because the intervals are disjoint.
By~\eqref{eq_suffix} the sum of $u$ over nonempty partial replacements is at most $2\psi X\log_\psi P$.
For full replacements the sum of $Q+r_t$ is at most $(Q/P+1)X\le(S\psi+1)X$.
In the bound for the child the corresponding sum is only $(Q/S)X/P\le\psi X$.

Let $D_j=2^jD_0$, where $D_0$ is a parameter satisfying~\eqref{eq_root_dom} for the initial search problem throughout the stream.
In batch $t$ at depth $j$, let $r_{j,t}$ count the structural edits and $w_{j,t}$ the cost edits.
The total charge over these $k$ batches at depth $j$ is $Z_j = \sum_{t=1}^k (D_j r_{j,t} + w_{j,t} + 1)$.
By~\eqref{eq_work} and~\eqref{eq_pass}, the estimates just proved give
\begin{equation}\label{eq_amort}
    \text{work at depth } j \le S^{O(1)}\ell^{O(j+1)} Z_j,
                 \qquad Z_{j+1}\le R^{O(1)} Z_j .
\end{equation}
Here $\psi(1+\log_\psi P)\le R^{O(1)}$.
The work bound also holds at the terminal depth.
Iterating the second inequality and summing the first bounds the total work by
\begin{equation}\label{eq_total}
         S^{O(1)} R^{O(d+1)}\ell^{O(d+1)} Z_0
                          = 2^{O(\ell^{7/8})} Z_0 .
\end{equation}
In fact $(d+1)\log_2 R=O(\ell^{1/8+3/4})$.
A factor $S$ in place of $R$ in the second inequality of~\eqref{eq_amort} would lose the subpolynomial bound.
This proves the deterministic prefix assertion.

\Needspace{25\baselineskip}
\subsection{Expected work at a specified update}
Choose $z$ uniformly in $\{0,\ldots,P-1\}$, independently at each nonterminal depth, once at initialization.
Fix the entire stream coming into a depth before exposing the shift there.
This is possible since the choices, names and changes sent by an ancestor do not depend on the answers or the random choices at any descendant.
In particular object names are given by local counters, independently of physical memory addresses.

For a fixed incoming batch, its two coordinates $x,x+r$ are now fixed.
The probability that $(x,x+r]$ contains a grid point of spacing $L$ is at most $\min\{1,r/L\}$, since $L$ divides $P$.
The table compares the resulting expected charges on one batch of $r$ structural edits with the deterministic charges on a prefix of $X$ structural edits.
For a full replacement, Proposition~\ref{prop_step} uses $Q + r$ to bound local work and $Q/S$ to bound the edits sent to the child.
\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Charge, zero outside the indicated event & Prefix sum, $z=0$ & Expectation, uniform $z$\\
\midrule
$u$ for a partial replacement & $2\psi X\log_\psi P$ & $2\psi r\log_\psi P$\\
$Q+r$ locally for a full replacement & $(S\psi+1)X$ & $(S\psi+1)r$\\
$Q/S$ sent down for a full replacement & $\psi X$ & $\psi r$\\
\bottomrule
\end{tabular}
\end{center}
All entries are upper bounds.
For instance the last entry follows from $(Q/S)\min\{1,r/P\}\le\psi r$.
For the first row sum $2\psi L(r/L)$ over the possible largest crossed spacings below $P$.
No independence between grid spacings is used.

Recall that $D_j = 2^jD_0$ and put $b_{j,t} = D_j r_{j,t} + w_{j,t} + 1$.
Conditionally on the incoming stream at depth $j$, we obtain
\begin{equation}
   \EE[\text{work at depth }j\text{ on }t]\le S^{O(1)}\ell^{O(j+1)} b_{j,t},
           \qquad \EE[b_{j+1,t}]\le R^{O(1)} b_{j,t}.
\end{equation}
Iterate by conditional expectation and sum as in~\eqref{eq_total}.
The expected total work on the specified root batch $t$ is at most $2^{O(\ell^{7/8})} b_{0,t}$.
Since $b_{0,t} = D_0 r_{0,t} + w_{0,t} + 1$, this is the second bound of Theorem~\ref{thm_guide}.
In particular, no assertion about a shift conditioned on its own previous outcomes is needed.

\paragraph{Initialization and space.}
At initialization make one full construction per nonterminal depth and build the terminal data directly.
Each explicit list stores at most one record per edge of $G$.
In~\eqref{eq_pass} the argument $u$ is at most $2Q/S$ for a common prefix and is replaced by $Q/S$ otherwise.
Thus each structural batch sent down is polynomially bounded.
The bound on cost changes adds at most $2 R^{O(1)}D_j Q/S$ to a constant times the incoming count.
The counts stay polynomial since $D_j=2^jD_0$ and even a constant to the power $d$ is subpolynomial.
For every choice of shifts,~\eqref{eq_suffix} and Proposition~\ref{prop_step} give polynomial work per batch locally, including access to the saved structural versions.
There are polynomially many batches.
We may keep all persistent versions and use $O(\log n)$-bit addresses.
This proves Theorem~\ref{thm_guide} subject to Proposition~\ref{prop_step}.

\clearpage
\section{Shortening a marked cactus}\label{sec_short}
Fix the current guide $H$ and its buckets of points as in Section~\ref{sec_interface}.
We construct a smaller guide $H'$ and describe the two families of assignments on each link of $H'$.
The purpose of the construction is to preserve the point labels of required bonds that have a marked vertex on each shore.
We work with one state of $H$ throughout this section.

Partition $V(H)$ into clusters $C$ with $H[C]$ connected.
Mark both endpoints of every link joining different clusters.
A \emph{mark} designates a vertex that we want to keep represented by a vertex of the child.
We may mark further vertices.
Each cluster must contain at least one marked vertex.
The construction is performed within each cluster, leaving links between clusters separate.

\subsection{The underlying graph}
Fix a cluster $C$.
For vertices $u,v \in C$, put $u$ and $v$ in the same \emph{atom} if no cut of $H[C]$ of size at most two separates $u$ from $v$.
This is an equivalence relation because it is the intersection of the equivalence relations defined by the cuts of size at most two in $H[C]$.
Contract the atoms and discard loops.
The result is a cactus, a connected graph in which any two distinct cycles share at most one vertex.
We allow a cycle of length two.
For cactus representations of cut pairs see Tsin \cite[Theorem 3.13]{tsin}.
Here is a direct explanation for the quotient we use.
Two distinct contracted vertices can still be separated by a cut of size at most two, because all such cuts respect the atoms.
If two distinct cycles share at least two vertices, take a path in one cycle outside the other between successive visits to the other cycle.
Together with the two arcs of the other cycle this gives three edge-disjoint paths between the same two distinct vertices, a contradiction.

The blocks of the cactus are its bridges and cycles.
The bipartite graph joining each block to the atoms it contains is a tree.
Indeed it is connected, and a cycle of block incidences would give a path outside a block between two of its vertices.
We call this bipartite graph the \emph{incidence tree} of the cactus.
For every marked vertex of $C$, add one extra leaf adjacent to the atom containing that vertex.
Even when several marked vertices lie in one atom, add a separate leaf for each.
Call the minimal subtree containing all the extra leaves and their incident atoms the \emph{marked subtree}.
An atom or block is \emph{branching} if it has degree at least three in this subtree.
The neighbors of a cycle block in the subtree are its \emph{attachments}.

Keep every block in the subtree in full.
In particular, keep the atoms on a retained cycle even at positions that are not attachments.
Each remaining branch of the cactus meets the retained graph at a single atom.
\emph{Fold} the branch onto that atom by assigning every vertex of the branch to the atom.
An atom together with all vertices folded onto it forms a \emph{part}.
If only one atom contains marks, there is one part.
Select the following atoms as vertices of the child.
\begin{itemize}
\item Select all atoms with marks and all branching atoms.
\item On a branching cycle select every attachment.
\end{itemize}
Create the child links inside the cluster by the following rule.
\begin{enumerate}
\item On each branching cycle make one link per arc between successive attachments.
An arc is a chain of individual old links.
\item Away from the branching cycles, follow each path of the marked subtree between selected atoms with no selected atom in between.
The path gives a \emph{chain} of steps.
Each step is either a bridge or a whole cycle with two attachments.
In a cycle step, call the two paths around the cycle between its attachments the \emph{arms} of the step.
Replace the chain by a single child link and record the order of its steps and the order of the links along each arm.
\end{enumerate}
Finally add each link between clusters, retaining its interior and using its selected endpoint atoms.
Let $H'$ denote the resulting connected child.

For $k$ marked vertices in a cluster, this produces $O(k)$ selected vertices and links inside it.
Indeed, for $k\ge 2$ all leaves of the marked subtree are extra leaves.
The sum of degrees at its branching nodes is at most $3(k-2)$.
This pays for all branching atoms and all attachments and arcs on branching cycles.
Splitting the remaining paths at the selected atoms gives $O(k)$ chains.
The case $k=1$ produces one vertex.

\paragraph{Grouping items.}
We next specify the map from the items of the parent $H$ to the items of the child $H'$.
Recall that an item represents either a vertex or the interior of a link.
Each child bucket is the union of the point buckets of the parent items mapped to that child item.
First include in each part the interior items of the parent links of $H[C]$ with both endpoints in the part.
\begin{itemize}
\item Map all items of a selected part to its child vertex.
\item For a shortened link, map all items in the parts strictly between its ends to its interior.
Also map to this interior the interior items of all links along the chain, including the first and last links on each arm of a cycle step.
\item For a link joining different clusters, map its old interior item to its new interior item.
\end{itemize}
This partitions the parent items even when some of their point buckets are empty.
Each incidence of $\bar H'$ represents at most two incidences of $\bar H$ between groups, since a first or last step may be a cycle.
All remaining incidences are internal to a group.
For a set of child items, take the set of parent items mapped to them.
The two sets represent the same points, and the parent set has at most twice as many crossing incidences as the child set.
Applying~\eqref{eq_dom} in the parent proves~\eqref{eq_dom} in the child with parameter $2D$.
We record the identities of the represented incidences at each end, as well as the ordered positions inside the link.

\subsection{The choices on a shortened link}
Consider a shortened link whose endpoints have different labels.
Read the chain from the end labeled zero to the end labeled one.
A \emph{single step} consists of one parent link.
In particular, each step on an arc of a branching cycle is a single step.
A \emph{transition} is a step whose endpoints have different labels.
Call the parts where successive steps meet the \emph{joints} of the chain.
Include the two end parts among the joints.
All vertices and points in a part have the same label.
If the two endpoints of a parent link have the same label, every point in its interior receives that label.

We describe the two families of Section~\ref{sec_interface} for the shortened link.

\begin{itemize}
\item In the first family, choose one single step for the transition.
Choose an assignment from the first family of the parent link at this step.
Give every position before the step label zero and every position after the step label one.
The ordered list for the shortened link is the concatenation of the first-family lists of its single steps in chain order.
This list may be empty.
Each point has label one on a prefix, since a later choice moves the transition towards the end labeled one.
\item In the second family, choose any one step for the transition.
Again give every earlier position label zero and every later position label one.
For a single step, take all choices from the second family of its parent link.
For a cycle step, orient both arms from the attachment labeled zero to the attachment labeled one.
On each arm concatenate the first-family lists of its links in order.
Take every pair of choices, one from each arm's list.
\end{itemize}
A link between clusters keeps its two old families.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.1cm,y=0.95cm,atom/.style={circle,draw,fill=white,minimum size=5.5mm,inner sep=0pt},selected/.style={atom,very thick},font=\small]
\node[selected] (s) at (0,0) {$s$};
\node[atom] (u) at (1.45,0) {$u$};
\node[atom] (a) at (3.15,1) {$a$};
\node[atom] (b) at (2.55,-1) {$b$};
\node[atom] (c) at (3.75,-1) {$c$};
\node[atom] (v) at (4.85,0) {$v$};
\node[selected] (t) at (6.3,0) {$t$};
\draw (s)--(u)--(b) (a)--(v)--(c) (v)--(t);
\draw[very thick,blue] (u)--(a) (b)--(c);
\draw[-{Stealth},thick] (6.95,0)--(8.15,0);
\node[selected] (ss) at (8.85,0) {$s$};
\node[selected] (tt) at (11.6,0) {$t$};
\draw[very thick,blue] (ss)--node[above,text=black]{one link}(tt);
\end{tikzpicture}
\caption{Only $s,t$ are marked.
The shortened link has two first-family locations, $su$ and $vt$, if every old link has a unique first choice.
Its second family also allows a transition on each arm of the cycle.
The blue pair $ua,bc$ represents the cut with zero side $\{s,u,b\}$.}
\label{fig_chain}
\end{figure}

\Needspace{10\baselineskip}
\begin{lemma}[Projection]\label{lem_project}
For a required bond of $H$ with a mark on both shores, every required assignment is represented by a required assignment of $H'$ with the same labels on all points.
\end{lemma}
\begin{proof}
Recall that a required bond crosses at most two links of $H$.
Its restriction to a cluster therefore cannot separate two vertices of the same atom.
Thus all vertices of each atom have the same label.
A folded branch contains no mark away from its attachment.
A vertex in it with the opposite label from the attachment could not reach a mark of its own label along its shore.
Indeed no link between clusters leaves the branch away from the attachment, and every path out in the cluster meets the atom where the branch attaches.
Thus every part is uniform.
This argument uses no assumption that the subgraph induced by an atom is connected.

Consider the chain represented by a shortened link.
The only vertices of the chain that can be marked or have links leaving the chain and its folded parts are in the two end parts.
If both ends have the same label, an interior vertex of the opposite label could not reach a mark on its shore.
The same reasoning applies within a cycle step whose two attachments have the same label.
For opposite end labels the number of steps with opposite endpoint labels is odd.
Each such step uses at least one crossing, or at least two on a cycle.
Thus exactly one step changes labels.
If it is a cycle, each arm changes labels exactly once.
If two child links cross the cut, each accounts for exactly one crossing in the parent.
Each transition must then occur on a single step, and the parent assignment uses the first family at both crossings.
If just one child link crosses the cut, the second family on that link includes both the single-step and the cycle possibilities described above.
These conclusions also hold for the separate links between clusters.

Both labels occur at selected vertices.
A path within a shore between selected vertices projects to a walk within that shore in $H'$.
Each excursion into a shortened link either returns to the same end or goes between ends with equal labels.
Thus both projected shores are connected.
The choices above preserve every point label, including labels in interiors, so the costs agree.
\end{proof}

\Needspace{12\baselineskip}
\section{Exact costs on a shortened link}\label{sec_cost}
This section uses only the description of a chain in Section~\ref{sec_short} and the cost operations in Section~\ref{sec_interface}.
Even a chain of two steps may have very long lists of choices, since each step may already represent a chain shortened at an earlier level.
We first show how to minimize costs over two ordered lists given only access to interval minima.
We then use this operation for the two arms of a cycle and for cuts crossing two links.

\subsection{Two ordered lists}
\Needspace{10\baselineskip}
\begin{lemma}\label{lem_axes}
Given two nonempty lists of lengths $a$ and $b$, choose indices $1 \le i \le a$ and $1 \le j \le b$.
Each point has either a fixed bit or a bit determined by one of the indices.
In the latter case the bit is one on a specified prefix of the corresponding list and zero elsewhere.
The initial cost of choosing $(i,j)$ is $A(i) + B(j)$.
The integer arrays $A$ and $B$ are given by fixed oracles, each of which returns the minimum of its array on any specified interval of indices.

We can add or remove a unit cost for disagreement between two points.
For a fixed bit the edit specifies the bit.
For a variable bit the edit specifies the list and the length of the prefix on which the bit is one.
Each deletion removes one existing copy of a disagreement cost.
We can also add or subtract one on an interval of either array and report the minimum total cost over all pairs $(i,j)$.
All indices, costs and accumulated offsets fit in a constant number of words.
Initialization and each operation take $\log^{O(1)}(2+a+b)$ time, counting each oracle call as one operation.
The structure can be made persistent.
\end{lemma}
\begin{proof}
The matrix $F$ of costs has the Monge property
\begin{equation}\label{eq_monge}
            F(i,j)+F(i',j')\le F(i,j')+F(i',j)
                 \qquad(i<i',\ j<j').
\end{equation}
Indeed, let $p_i$ and $q_j$ be the bits of two points whose labels depend on the first and second lists, respectively.
The contribution of their disagreement to $F(i,j)$ is
\begin{equation}
                 p_i + q_j - 2p_i q_j .
\end{equation}
The first two terms are row and column additions.
Apply the last term by two unit subtractions on the prefix rectangle.
A negative multiple of a product of prefix indicators satisfies~\eqref{eq_monge}.
For deletion reverse these operations.
Every intermediate matrix is Monge, since the deleted cost was present.
If both bits depend on the same list, they disagree exactly on the interval between their prefix endpoints.
If one bit is fixed, disagreement occurs on a prefix or suffix of the other list.
Two fixed bits contribute a constant.
It suffices to treat a signed unit addition on a rectangle $I\times J$ for which the matrix before and after the operation is Monge.

\paragraph{One column at a time.}
For a row interval $I$ write $m_I(j)=\min_{i\in I}F(i,j)$.
If $I$ lies strictly before $K$, then
\begin{equation}\label{eq_switch}
                     m_K(j)-m_I(j)\quad\text{is nonincreasing in }j .
\end{equation}
For $j<j'$ take a minimizing row in $K$ at $j$ and one in $I$ at $j'$ and apply~\eqref{eq_monge}.
This is the single change of minimizer used in Monge envelope queries \cite{monge,monge2,monge3}.

Use a balanced binary interval tree on the rows.
Each internal node represents a row interval split into an earlier interval $I$ and a later interval $K$.
Store the first column $j$ with $m_K(j) \le m_I(j)$, or $b+1$ if no such column exists.
At any node store additions common to its rows as a function of the column, by a balanced dictionary of interval endpoints with subtree sums.
To find the minimum in a specified column below a node, follow the comparisons to a leaf and add the offsets along the path, including any from strict ancestors.
To compute $m_I(j)$ take the minimum over the $O(\log(2+a))$ maximal tree intervals in $I$.
These queries take polylogarithmic time.

\paragraph{All column minima.}
For each column $j$, let the value stored at $j$ be the minimum of $F(i,j)$ over all rows $i$.
Maintain these $b$ values in a second interval tree that supports adding a constant on an interval and reading the minimum over all columns.
The latter minimum is the answer to the query in Lemma~\ref{lem_axes}.
Before editing $I\times J$, let $P_1,P_2$ be the row intervals before and after $I$.
The minimum over no rows is $+\infty$.
Since costs are integral, adding one increases the column minimum exactly at
\begin{equation}
      j\in J,\qquad m_I(j)<m_{P_1}(j),\qquad m_I(j)<m_{P_2}(j).
\end{equation}
For subtraction use both weak inequalities, since a tie becomes a strict improvement.
By~\eqref{eq_switch} the first comparison holds on a suffix and the second on a prefix.
Find their intersection with $J$ by binary search using the old row tree.
Apply the signed addition on that one interval in the column tree.

Record the addition on $J$ at the maximal row nodes contained in $I$.
All comparisons in fully covered nodes are unchanged.
Recompute comparisons at the $O(\log(2+a))$ partly covered nodes from the bottom up, using binary search on the two children's minima.
In these comparisons common ancestor offsets cancel.
All lower comparisons are already valid, and the final Monge property suffices for the search.

\paragraph{Avoiding linear initialization.}
The initial minimum on any rectangle is the sum of the two supplied interval minima.
Until a row node needs to be opened, its subtree has no edits except additions common to all its rows.
A minimum there is available by the initial oracle and the common offsets.
When opening the node, its two children's initial comparison is obtained from the same oracles.
Use the same convention in the column tree, whose initial minimum on a column interval uses the full row interval.
Thus a query or edit visits only polylogarithmically many nodes even if both trees start empty.
All trees and dictionaries can use path copying \cite{persistent}.
The only calls outside these trees are to the two fixed initial oracles.
\end{proof}

\subsection{One chain}
\Needspace{10\baselineskip}
\begin{lemma}\label{lem_link}
Consider a link of the child at depth $j+1$.
Let $b$ count the items of its parent at depth $j$ mapped to the interior of this link.
Count each item of a folded part in the interior, and exclude the two end parts.
Given the root pointers of the parent cost structures, we can build the child link's cost structures in time
\begin{equation}\label{eq_link}
                       D(b+1)^{O(1)}\ell^{O(j+1)}.
\end{equation}
Each subsequent cost operation on this link specified in Section~\ref{sec_batches} takes $\ell^{O(j+2)}$ time, independently of $b$ and $D$.
\end{lemma}
\begin{proof}
Recall that an item of the parent guide is either a vertex or a link interior.
An address in the child link first identifies the parent item containing the point.
If this item is the interior of an older link, the address continues with the position inside that older link.
Store one map entry per parent item in the new interior, without listing its points.
For an old link used backwards, reverse its first list and complement the bits.
A prefix endpoint $i$ in a list of length $a$ becomes $a-i$, with endpoint zero for the empty prefix.
A pin uses the complemented fixed bit, and an edge internal to the old link has the same disagreement cost after complementation.

\paragraph{First family.}
Concatenate the first lists of the single steps, omitting empty lists.
For each step record the length of the concatenation preceding it.
For a point strictly inside a single step, its prefix endpoint in the new list is its prefix endpoint in the parent link plus the length preceding the step.
At the initial joint the prefix endpoint is zero.
At each later joint it is the total length of the lists through the preceding step.
For a point strictly inside a cycle step, the prefix endpoint is the total length preceding that step, since a first-family transition cannot occur on a cycle step.
Each point in a folded part has the prefix endpoint of the vertex to which the part was folded.
The same concatenation rule applies on either arm of a cycle when the arm is used separately.

Consider a particular entry of the concatenated list.
Initially its cost counts only the edges of $G$ internal to the parent link at which the transition occurs.
The cost structure of that parent link already accounts for these edges.
All other parent links have equally labeled ends and contribute zero internal cost.

We must also account for the explicit parent records with both endpoints inside the new link.
If the two prefix lengths of such an edge are $i \le i'$, its endpoints disagree exactly at indices $i + 1,\ldots,i'$.
Add one to the cost on that interval for an insertion, and subtract one for a deletion.
More precisely, if those endpoints are $i\le i'$, the edge contributes one at positions $i+1,\ldots,i'$.
Use a balanced tree of lengths and minima for the concatenation.
A query interval has at most two partial old lists, handled by their saved roots.
This gives an immutable initial interval oracle.
As in Lemma~\ref{lem_axes}, a sparse interval tree on top of it can store subsequent interval additions.

\paragraph{Second family.}
For each step, consider all assignments whose transition is at that step.
Store the minimum cost of these assignments as the entry for that step.
Maintain the entries in an interval tree supporting addition on a range and queries for the minimum.
Omit a step if it has no feasible assignment.
Its feasibility is fixed for the lifetime of the link description.
For a single step, compute the entry using a private copy of the second-family structure of its parent link.
A cycle step uses the two arm concatenations as the initial arrays of Lemma~\ref{lem_axes}.
There is no feasible choice on a cycle if one of the two lists is empty.
Every point outside the step has a fixed bit in this entry.
In particular a point at a joint between steps always has a fixed bit for a specified transition step.
Points at internal vertices along an arm may vary and use that arm's prefix endpoints.

\paragraph{Which entries change.}
Order the steps as $1,\ldots,k$.
Number the joints from $0$ to $k$ in chain order, so step $i$ joins joints $i - 1$ and $i$.
Assign position $2i$ to every point at joint $i$ and position $2i - 1$ to every point strictly inside step $i$.
If the transition occurs at step $i$, every point at a position less than $2i - 1$ has label zero and every point at a larger position has label one.
Consider an edge of $G$ with endpoint positions $x \le y$.
Use sign $+1$ for an insertion and $-1$ for a deletion.
For each step $i$ with $x < 2i - 1 < y$, the endpoint at $x$ has label zero and the endpoint at $y$ has label one for every choice at step $i$.
Add the sign to all these entries in one interval operation.
For $2i-1<x$ or $2i-1>y$ there is no change.
It remains to examine the at most two steps $i$ with $2i - 1 = x$ or $2i - 1 = y$.
Skip each infeasible step.
For a single step, two endpoints inside the step give an internal edge edit.
If only one endpoint is inside, the other endpoint has a fixed label $c$.
The edge then contributes a pin with label $c$ on the inside endpoint.
For a cycle step, edit the disagreement cost in the matrix of the two arms.
In each case compute the minimum for this step before and after the edit.
Add the new minimum minus the old minimum to the step's entry, retaining all offsets from earlier interval additions.
Treat a pin with label zero on the new link as an edge to position $0$, and a pin with label one as an edge to position $2k$.
This also covers two endpoints at the same joint, which never contribute.

In particular, an edit internal to an older link may move a minimizing index far along its first list.
On every axis using this list, the operation on the \emph{entries} is still just the interval between the two point thresholds.
Replacing the interval by a change in the minimum of the old list would give incorrect matrix costs.

\paragraph{Building and updating the structures.}
Start with the unpinned roots on the constituent links as above.
Insert each explicit parent edge with both endpoints in the new interior once.
There are $O(D(b+1))$ such edges by~\eqref{eq_dom}, since the immediate items in the interior have total incidence degree $O(b+1)$.
Indeed there are at most four incidences to the end parts, and each inside link item has degree two.
This accounts for all costs, since any remaining parent edge internal to an item is already represented by a link root or is uniform.

All local operations use balanced trees and immutable initial oracles.
An individual operation makes only $\ell^{O(1)}$ elementary operations and $\ell^{O(1)}$ calls on links of strictly smaller nesting depth.
To see the latter bound, an interval query on an initial concatenation uses at most two partial old lists, a matrix operation makes polylogarithmically many such queries, and a second-family edit visits at most two exceptional steps.
No call to an earlier version of the same matrix is needed.
The length of every first list is at most the number of root links in its expansion, since the concatenations use disjoint constituents.
All index logarithms are therefore $O(\ell)$.
Starting with the trivial root links, the operation bound follows by induction.
The number of immediate structures and explicit insertions at construction gives~\eqref{eq_link}.
\end{proof}

\subsection{Small connected shores}\label{sec_local}
For a positive integer $B=S^{O(1)}$, consider all nonempty proper vertex sets $X$ of $H$ such that $H[X]$ is connected, $\vol_H(X)\le B$ and $1\le|\dd_H(X)|\le 2$.
Here $\vol_H(X)$ is the sum of the degrees in $H$ of vertices in $X$.
For each such set $X$, label $X$ one and its complement zero.
If one link crosses $X$, minimize over its second family.
If two links cross $X$, minimize over the pairs of first-family assignments.
We maintain the minimum of these costs over all listed sets $X$, including sets with disconnected complements.
The list is independent of the marks used for shortening.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem_local}
After polynomial initialization the minimum for these sets can be maintained in
\begin{equation}\label{eq_local}
                   S^{O(1)}\ell^{O(j+1)}(D r+w+1)
\end{equation}
time per batch at depth $j$.
\end{lemma}
\begin{proof}
Use a bounded search, in the spirit of the local searches of \cite{jst,ehl25,ehl}.
Fix a starting vertex and an order for scanning the incidences at each vertex.
Run a graph search from the starting vertex for every choice of at most two scan indices among $1,\ldots,B$.
At the chosen indices skip the incidence being scanned.
Before scanning a new vertex, check whether adding its degree would bring the total degree above $B$.
If so, stop this search.
When a search finishes, check the volume, boundary size and connectedness of the set it found.
For any desired set $X$ containing the starting vertex, one search skips exactly the incidences leading from $X$ to its complement.
This search reaches every vertex of $X$ because $H[X]$ is connected.
Thus there are $O((B+1)^2)$ sets through a specified vertex, and they can be listed in $(B+1)^{O(1)}\ell^{O(1)}$ time.
Keep one copy of each set indexed by its sorted vertex names and reverse lists at the vertices.

Label all vertices of $X$ one and all other vertices zero.
For one crossing link use the second-family structure with pins.
For two crossing links orient them from zero to one and use Lemma~\ref{lem_axes} on their first lists.
Absent choices give $+\infty$.
Start with the internal costs of the crossing links.
Insert the disagreement cost of each explicit edge of $G$ with at least one endpoint in a vertex bucket of $X$, in the interior of a link with both ends in $X$, or in the interior of a crossing link.
Count each edge only once.
All omitted explicit costs are zero.
Two fixed bits give a scalar, one variable bit gives a pin or an interval, and two variable bits use the corresponding link or matrix structure.
The number of inserted records is $O(D(B+1))$ by~\eqref{eq_dom}.
Keep the answers in a balanced search tree.

Call a vertex affected if the batch inserts or deletes that vertex or edits any link incident to it.
Discard every stored set containing an affected vertex.
From each affected vertex still present after the batch, enumerate the new sets containing that vertex.
Every surviving set has the same internal and crossing links and the same volume.
It remains proper because it has at least one crossing.
New parts outside it receive label zero.
A cost edit consults the lists of its endpoint vertices, using both incident vertices for an address in a link interior.
Process each surviving set just once per cost edit, even if several of these lists contain it.
An edit internal to a link is needed only for sets crossed by that link.
Handle surviving sets by these edits, and build the new sets from the final costs.
Each structural edit therefore costs $D(B+1)^{O(1)}\ell^{O(j+1)}$ and each cost edit costs $(B+1)^{O(1)}\ell^{O(j+1)}$.
This gives~\eqref{eq_local}.
\end{proof}

If the guide size bound is $Q \le S^3$, use $B = 2Q$.
Every shore has volume at most $2|E(H)| \le 2Q$.
Hence the list contains both shores of every required bond, which proves the terminal case of Proposition~\ref{prop_step}.

\Needspace{12\baselineskip}
\section{Partitioning the guide}\label{sec_partition}
We partition the vertices of the current guide $H$ using only its links.
Recall the parameters $S$ and $R$ from~\eqref{eq_parameters} and put $\phi = 1/S$ and $\alpha = 1/R$.
We need two bounds on the same side of each cut that crosses at most two links inside a cluster $C$.
The volume of that side in $H$ bounds the time we spend inspecting it.
The number of links from that side to vertices outside $C$ bounds the number of changes we send to the child.
We can afford a factor $1/\phi = S$ in the volume bound.
In the second bound we can afford only $1/\alpha = R$, up to the loss from successive refinements.

Fix a cluster $C \subseteq V(H)$.
An \emph{exterior incidence} of $C$ is the end in $C$ of a link with its other end outside $C$.
For $X \subseteq C$, let $\out_C(X)$ be the number of exterior incidences of $C$ at vertices of $X$.
Recall that $\vol_H(X)$ sums the degrees in the full guide $H$, counting parallel links separately.
Hence $\vol_H(X) = \vol_{H[C]}(X) + \out_C(X)$.
Define the \emph{weight} of $X$ in $C$ by
\begin{equation}\label{eq_W}
             W_C(X) = \phi \vol_{H[C]}(X) + \alpha \out_C(X).
\end{equation}
Write $E_H(X,C \setminus X)$ for the links joining $X$ to the rest of $C$.
We require $H[C]$ to be connected and the following inequality to hold with an integer \emph{slack} $f \ge 1$.
\begin{equation}\label{eq_exp}
    f |E_H(X,C \setminus X)| \ \ge\ \min\{W_C(X), W_C(C \setminus X)\}
                  \qquad (X \subseteq C).
\end{equation}
To interpret~\eqref{eq_exp}, start with $H[C]$.
For each exterior incidence at a vertex of $C$, add $a = \alpha/\phi$ loops at that vertex as in \cite[Section 3]{grst}.
Here $a$ is an integer and each auxiliary loop counts once towards the degree.
We call the sum of the resulting degrees on $X$ the \emph{padded volume} of $X$.
This sum is $W_C(X)/\phi$.
The conductance of this graph is the minimum, over cuts with both sides of positive volume, of the number of crossing links divided by the smaller of the two padded volumes.
Thus~\eqref{eq_exp} requires conductance at least $\phi/f$.

\paragraph{Static decomposition.}
For any nonempty $A \subseteq V(H)$ let $m = \vol_H(A)$ and $b = \out_A(A)$.
In $S^{O(1)} (|A| + m)$ time we can partition $A$ into clusters satisfying~\eqref{eq_exp} with $f = 1$ such that
\begin{equation}\label{eq_static}
           \sum_{C \subseteq A} \out_C(C)
                     \le R^{O(1)} (b + \phi m),
\end{equation}
where the sum is over the output clusters.
This is the deterministic version of boundary-linked expander decomposition \cite[Definition 4.2, Theorem 4.5, Section 4.3 and Corollary 8.4]{grst}, using \cite{cgl}.
Appendix~\ref{sec_static} also derives exactly what we use from ordinary expander decomposition.
The loss $2^{O((\log n)^{2/3}(\log\log n)^{O(1)})}$ and fixed powers of this loss are absorbed by $R$.
Our $\alpha$ is sufficiently small for Corollary 8.4.
For each output cluster with conductance bound $\phi_i \ge \phi$, the product of $\phi_i$ and its padded volume on a set $X$ counts at least $\phi$ per internal incidence and at least $\alpha$ per exterior incidence.
Applying this bound to both sides of each cut gives~\eqref{eq_exp} with the same $\phi$ and $\alpha$ for every cluster.
It suffices to give the algorithm the internal adjacency lists and the exterior counts on $A$.
Exterior edges can also be represented by edges to fresh vertices outside $A$.
Take isolated vertices separately.
In the decomposition and pruning algorithms, each parallel link contributes separately to every edge count \cite[Sections 3 and 7]{grst}.

\Needspace{10\baselineskip}
\begin{lemma}[Changing the partition]\label{lem_prune}
Suppose all clusters satisfy~\eqref{eq_exp} with slack $f \le 38^h$.
Suppose we receive one batch of $r$ structural edits as defined in Section~\ref{sec_batches}, with the guide connected before and after the batch.
For each old cluster $C$ we can find a set $P_C \subseteq C$ to remove.
Keep $C \setminus P_C$ as a cluster if it is nonempty.
Partition the surviving vertices of the removed sets together with the newly inserted vertices into new clusters.
The new slack is at most $38f$.
The time is $S^{O(1)}r$ with access to the old adjacency lists, degrees and cluster totals.
With $W_C$ and the edges in the following sum measured before the edits,
\begin{equation}\label{eq_prune}
     \sum_C W_C(P_C) = O(fr), \qquad
     \sum_C |E_H(P_C,C \setminus P_C)| = O(r).
\end{equation}
The new clusters made from removed and new vertices have a total of $R^{O(1)}r$ exterior incidences.
The total number of links between clusters increases by at most $R^{O(1)}r$.
\end{lemma}
\begin{proof}
Compare the states before and after the batch and discard insertions that are canceled by deletions in the same batch.
For this comparison keep deleted vertices as isolated vertices until the end.
For each old cluster $C$ let $r_C$ count the link edits with at least one endpoint in $C$.
An edit contributes to at most two old clusters, so $\sum_C r_C \le 2r$.
A vertex deletion in a nontrivial connected guide involves deletion of every incident link.
A change involving a one-vertex guide can be handled by rebuilding the changed guide of size $O(1+r)$, with the old cluster entirely removed if necessary.

If $r_C = 0$ keep $C$ and do no work there.
Process the remaining clusters as follows.
If $120 f r_C \ge W_C(C)$, put $P_C = C$.
Otherwise apply fully dynamic pruning \cite[Theorem 6.1]{grst} with parameters $\phi/f,\alpha/f$ and loop multiplier $a$.
The theorem applies because $r_C$ is less than $W_C(C)/(120f)$.
We obtain $W_C(P_C) \le 32fr_C$ and at most $16r_C$ old links from $P_C$ to its remainder.
The remainder satisfies~\eqref{eq_exp} with slack $38f$.
Appendix~\ref{sec_flow} gives the local implementation for a single batch to make explicit why no scan of a large cluster is required.
Drop any deleted isolated vertices still in the remainder.
They have zero new weight and no remaining incidences.
Moving them to $P_C$ adds at most $2r_C$ old incidences, since all their old incident links were deleted.
Positive weight at every vertex of a nontrivial connected final guide implies connectedness of each remaining cluster by~\eqref{eq_exp}.

Let $A$ be the union of the newly inserted vertices and the vertices of the sets $P_C$ still present after the batch.
By~\eqref{eq_prune}, $\vol_{H_{\rm new}}(A) \le O(fr/\phi + r)$ and $\out_A(A) \le O(fr/\alpha + r)$.
The latter bound counts old exterior incidences of removed vertices, old links to remainders and edits.
Apply~\eqref{eq_static} to $A$ in the new guide, using the empty partition if $A$ is empty.
Since $f \le R$ for large $n$, this proves the bound for the new clusters.
An unedited edge between different remainders was already between different old clusters.
This proves the last assertion.
All totals, lists of internal links and exterior counts can be updated by inspecting the edits and the incidences of removed or new vertices.
\end{proof}

\paragraph{Why repartition the removed set.}
Informally, consider a path on $S$ vertices with one link to the rest of its cluster and no exterior incidences.
The path has weight of order one since $\phi = 1/S$.
If pruning removes the path and we make every vertex a separate cluster, the $S - 1$ path links now join different clusters.
Applying~\eqref{eq_static} to the removed and new vertices bounds the number of such links.

\clearpage
\section{Small sides and the central atom}\label{sec_center}
Recall that the weight of $X \subseteq C$ is $W_C(X) = \phi \vol_{H[C]}(X) + \alpha \out_C(X)$.
We will use the same three thresholds at every depth and after every batch.
Let $F$ bound the slack, $T$ bound the weight of a small side of a cut, and $B$ bound the volume for the local search.
Set
\begin{equation}\label{eq_thresholds}
   F = 38^{h+1},\qquad
   T = 2F,\qquad B = 4T/\phi .
\end{equation}
We will use partitions with slack at most $F$.
In particular $T \le R$ for sufficiently large $n$.
In a cluster $C$, each cut of $H[C]$ crossing at most two links has at least one side of weight at most $2F = T$ by~\eqref{eq_exp}.
Call $C$ small when $W_C(C) \le 4T$, and large otherwise.

\Needspace{10\baselineskip}
\begin{lemma}[Central atom]\label{lem_center}
Let $C$ be a large cluster, so $W_C(C) > 4T$.
Recall that the atoms of $H[C]$ are the equivalence classes defined by cuts of size at most two in $H[C]$.
Form the incidence tree of atoms and blocks as in Section~\ref{sec_short}, before adding leaves for marks.
For an atom $K$, delete its node from this tree.
Call the union of the atoms in any one remaining component a \emph{branch at $K$}.

There is a unique atom $K$, called the \emph{central atom}, for which every branch $X$ at $K$ satisfies $W_C(X) \le T$.
These sets $X$ are exactly the inclusion-maximal nonempty connected vertex sets in $H[C]$ with weight at most $T$ and at most two links to the rest of $C$.
\end{lemma}
\begin{proof}
Put the weight of each atom at its node and weight zero at block nodes.
Choose a weighted centroid, a node whose removal leaves no component with more than half the total weight.
Such a node exists by walking towards an overweight component as long as there is one.

If the centroid is a block, each component there is separated by at most two links and hence has weight at most $T$.
This is impossible for a bridge.
For a cycle take consecutive components, in cycle order, until their weight first exceeds $T$.
Their weight is at most $2T$ and the complement has weight greater than $T$.
The two links at the ends of the interval contradict the cut bound.
The centroid is therefore an atom $K$.
Each component at $K$ is separated from the rest by one or two links, and so has weight at most $T$.
Every other node has a component towards $K$ with more than half the weight.
This proves uniqueness.

We next prove that each branch $X$ at the central atom $K$ induces a connected subgraph of $H[C]$.
Call the links from $X$ to $C \setminus X$ the \emph{exits} of $X$ in $C$.
Deleting the one or two exits of $X$ leaves all vertices of any one atom in the same connected component, by the definition of an atom.
The connected subgraph on the corresponding cactus vertices therefore lifts to a connected subgraph on $X$.
Every exit of $X$ has its other end in $K$.

Suppose a connected set $A \subseteq C$ has $W_C(A) \le T$ and at most two links to $C \setminus A$.
If $A$ meets $K$, it must contain all of $K$, since the cut cannot split an atom.
Every branch meeting $C \setminus A$ then contributes a distinct link to the boundary of $A$.
Indeed, each branch is connected and has a link to $K$.
Thus $C \setminus A$ lies in at most two branches and has weight at most $2T$.
This contradicts $W_C(C) > 4T$.
Hence $A$ avoids $K$ and by connectedness lies in a single branch.
This proves the characterization.
\end{proof}

\paragraph{Finding the branch at a specified vertex.}
Let $v$ be a vertex of a large cluster $C$ with central atom $K$.
In $S^{O(1)}$ time we can either determine that $v \in K$ or find the unique branch at $K$ containing $v$.
Enumerate the connected sets $X$ in $H[C]$ containing $v$ with $W_C(X) \le T$ and at most two links to $C \setminus X$.
To do this, search $H[C]$ from $v$ with a fixed order of processing incidences.
Guess up to two incidence numbers to skip among the first $B$ processed, and validate the resulting set.
For a desired set there is a run that skips exactly its exits.
Stop as soon as the weight of admitted vertices exceeds $T$.
Use stored degrees and exterior counts before scanning a vertex.
Since $W_C(X) \ge \phi \vol_H(X)$, every completed search within the bound scans at most $B$ incidences.
By Lemma~\ref{lem_center} the largest valid set through $v$ is its branch, and no such set exists if $v \in K$.
This is the search of Lemma~\ref{lem_local} on the induced graph with a different stopping rule.

\paragraph{The marks and the child.}
Mark both ends of each link joining different clusters.
In addition, mark one arbitrary vertex of each small cluster and one vertex of the central atom of each large cluster.
The construction of Section~\ref{sec_short} uses the extra mark in a large cluster only to select the central atom.
Thus we can keep a single name for the corresponding child vertex while the cluster stays large, even when the central atom changes.
The local lists of Section~\ref{sec_local} contain all connected shores of volume at most $B$ with one or two crossing links and are independent of these marks.
If $e$ links join distinct clusters, there are at most $1 + e$ clusters by connectedness.
The child has size $O(1+e)$ by the count in Section~\ref{sec_short}.

For small clusters do the shortening on the whole induced graph.
In a large cluster fold every branch without an exterior incidence into the central vertex.
Shorten each remaining branch $X$ separately.
To shorten $X$, start with $H[X]$ and add a single vertex representing the central atom $K$.
Replace each of the one or two links from $X$ to $K$ by a link from its endpoint in $X$ to the added vertex, keeping the link interior.
Mark the added vertex and all vertices of $X$ incident to links leaving $C$.
After shortening the branches, identify their added vertices with one child vertex representing $K$.
This gives the shortening of the whole cluster.
In fact no cut of size at most two splits $K$.
For a separation inside $X$ or between $X$ and $K$, all other branches may take the label of $K$ without increasing the cut.
Conversely a cut of the graph with the extra vertex extends to one of the same size in $H[C]$.
The atoms and block incidences on this branch are therefore the ones in the full cactus.
Selection of the central atom separates all the chains in different branches.

A small cluster has guide volume at most $B$ and at most $4T/\alpha$ exterior incidences.
A branch has guide volume at most $T/\phi$ and at most $T/\alpha$ exterior incidences.
Thus an individual shortening takes $S^{O(1)}$ structural work and yields only $R^{O(1)}$ child items.
For example one may determine all atoms of these small graphs by trying all deletions of at most two links.
The interior of any one shortened link has $O(B+1)$ parent items even if it is incident to a central vertex of unbounded degree.
The parts at the two ends of the shortened link are excluded.

\paragraph{Cuts handled at the present level.}
Recall that a required bond has connected shores and crosses one or two links of $H$.
We compute the local minimum of Lemma~\ref{lem_local} with volume bound $B = 4T/\phi$.
Suppose one shore of a required bond contains no mark.
The shore lies in one cluster $C$, since it is connected and both ends of every link between clusters are marked.
If $C$ is small, the entire cluster has volume at most $B$ in $H$.
If $C$ is large, the shore avoids the central atom, since the central atom contains a mark and the bond cannot split an atom.
The shore then lies in one branch, of volume at most $T/\phi$.
In either case the local list contains the shore.

Every other required bond has a mark on each shore.
By Lemma~\ref{lem_project} the child represents every required assignment of such a bond with the same cost in $G$.
Both the local search and the child return costs of proper cuts whenever their answers are finite.
Thus the smaller of their answers satisfies the specification of Section~\ref{sec_interface}.

\Needspace{23\baselineskip}
\subsection{Comparing two shortened guides}\label{sec_compare}
Fix one batch of $r$ structural edits to $H$ and apply Lemma~\ref{lem_prune} once.
We compare the shortened guide before the batch with the shortened guide after the batch.
Only the structure and the addresses of points enter this comparison.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.05cm,y=0.9cm,vertex/.style={circle,draw,fill=white,minimum size=5.5mm,inner sep=0pt},font=\small]
\foreach \xoffset/\edgecount in {0/3,7/2}{
\begin{scope}[xshift=\xoffset cm]
\ifnum\edgecount=3
\draw[blue,dashed,rounded corners=9pt] (-.7,-.85) rectangle (2.65,.85);
\node[blue] at (1,-1.23) {central atom};
\else
\draw[blue,dashed,rounded corners=9pt] (1.55,-1.32) rectangle (4.45,1.32);
\node[blue] at (3,-1.69) {one branch};
\fi
\node[draw,rounded corners=3pt,fill=white,minimum height=8mm] (K) at (0,0) {$K_0$};
\node[vertex] (v) at (2.1,0) {$v$};
\node[vertex] (x) at (3.85,.78) {$x$};
\node[vertex] (y) at (3.85,-.78) {$y$};
\draw (K) to[bend left=27] (v) (K) to[bend right=27] (v);
\ifnum\edgecount=3 \draw[very thick] (K)--(v);\fi
\draw (x)--(v)--(y);
\end{scope}}
\draw[-{Stealth},thick] (4.85,0)--(5.85,0);
\end{tikzpicture}
\caption{Why we inspect branches both before and after a deletion.
Let $K_0$ be a large clique and let the parallel links to $v$ all start at the same vertex of $K_0$.
Deleting the thick link removes $v$ from the central atom.
The old branches $\{x\}$ and $\{y\}$ contain neither endpoint of the deletion.
Both are found by searching for the new branch at $v$.}
\label{fig_branch}
\end{figure}

\Needspace{10\baselineskip}
\begin{lemma}\label{lem_compare}
Suppose the partitions on both sides of an application of Lemma~\ref{lem_prune} have slack at most $F$.
An application on $r$ structural edits changes at most $R^{O(1)}r$ child vertices and links, counting a replacement as two changes.
An unchanged child link has the same ends, the same ordered description on parent items, the same interior items with the same addresses, and the same parent incidences at its two ends.
Consider the parent items that are inserted, deleted or mapped to a different child item.
Sum their degrees in the subdivided parent guide $\bar H$ separately before and after the batch.
The sum of these two numbers is $S^{O(1)}r$.
We can find and record all these changes in $S^{O(1)}r$ time.
\end{lemma}
\begin{proof}
Use a fresh name when rebuilding a child link.
Orient each stored description once.
Ignore all changes of costs here.
The descriptions record the structural positions that will be used to address costs.

\paragraph{Clusters and remainders.}
By Lemma~\ref{lem_prune}, the entire removed and new region can be scanned within the time bound, in both states.
The old exterior incidences on removed vertices number $O(fr/\alpha)$.
The new clusters have $R^{O(1)}r$ exterior incidences in total.
Hence these new clusters give only $R^{O(1)}r$ new child items, including their representatives, since each proper cluster has at least one exterior incidence.
A changed instance with just one cluster contributes at most one extra representative.

Consider old clusters with some incident edit, including those removed entirely.
There are $O(r)$ such clusters.
For each, compare the old cluster $C$ with its remainder $C'$.
If either is small or empty, rebuild both descriptions as needed.
Indeed the absolute change from $W_C(C)$ to $W_{C'}(C')$ is bounded by the removed weight plus $O(1)$ per old link to the remainder and per incident edit.
The sum of these bounds is $O(fr)$.
For the pairs in question the sum of the two weights is therefore $O((T+f)r)$.
This pays for $S^{O(1)}r$ incidences and $R^{O(1)}r$ exterior incidences.
Untouched clusters keep their descriptions.

\paragraph{Two large clusters.}
Suppose both $C$ and $C'$ are large.
Keep the name of the central vertex, even if the vertex set of its atom has changed.
Call a vertex of $C'$ \emph{distinguished} if it is an endpoint of an edited link or had a neighbor in the removed set $P_C$ in the old graph $H[C]$.
There are $O(r)$ distinguished vertices over all remainders by~\eqref{eq_prune}.
At every other vertex of $C'$ both the internal and exterior incidence lists of the cluster are unchanged.
Consequently the weight of each such vertex is unchanged.

Take the union $A_C$ of $P_C$, the old branches containing a distinguished vertex and the new branches containing a distinguished vertex.
A distinguished vertex belonging to both central atoms need not be included.
The total guide volume of these unions in the two states is $S^{O(1)}r$.
Indeed each included branch has volume at most $T/\phi$ in its own state, and the changes of degrees over common vertices sum in absolute value to at most twice the number of link edits.
The total number of exterior incidences on these unions in the two states is $R^{O(1)}r$.
Use $T/\alpha$ per branch and $\sum_C W_C(P_C)/\alpha$ on old removed vertices.
For removed vertices present in the new state use the fresh clusters' exterior bound in Lemma~\ref{lem_prune}.
For surviving vertices in $C'$ only the edits and the old links from $P_C$ to $C'$ can change exterior counts.

We claim that $A_C$ contains every old branch that changes and every new branch that changes.
A branch changes if its vertex set, its incident links or its exterior incidences change.
Figure~\ref{fig_branch} shows why a search in just the old guide could miss a changed branch.
An old branch wholly inside $P_C$ is accounted for directly.
An old branch meeting both $P_C$ and $C'$ contains a distinguished vertex, by its connectedness.
An old branch disjoint from $P_C$ and all distinguished vertices still qualifies as a connected set of weight at most $T$ with at most two exits in $H[C']$.
By Lemma~\ref{lem_center} it is contained in a new branch.
If the containment is strict, the new branch must contain a distinguished vertex, since otherwise it qualified before and contradicts old maximality.
For a new branch avoiding distinguished vertices apply the reverse argument.
An old branch containing it strictly either meets $P_C$ and $C'$ or contains a distinguished vertex for the same maximality reason.
An identical branch with different incident links or exterior status also meets a distinguished vertex.
This proves the assertion.

Find $A_C$ by the bounded searches at the distinguished vertices, using the old and new adjacency lists.
Search from the vertices of $A_C$ in $C$ and from those of $A_C \cap C'$ in $C'$ to recover the branches as needed.
One can store the membership of all branches, including the unmarked ones.
When a branch is unchanged and meets $A_C$ we can also process the whole branch, since it is included in $A_C$.
These operations take $S^{O(1)}r$ time.
A high-degree vertex remaining in the center requires only its changed incidences.
In particular the algorithm never scans the entire exterior list of a central vertex solely because one of its marks changed.

\paragraph{Items and links.}
Only branches with an exterior incidence require a description away from the central vertex.
The number of child vertices and links they contribute, excluding the center, is bounded by a constant times the number of exterior incidences there.
The lists of immediate items and addresses are charged to the $S^{O(1)}r$ bound on inspected volume.
All other affected branches fold into the center.
Each link between clusters is processed separately if it was edited, changed status or changed an endpoint in the child.
A change at its other endpoint does not change the shortening on an untouched branch.
This proves the bound on child changes.
All items that move lie in the inspected regions or are interiors of incident or edited links.
A link interior has incidence degree two.
A vertex outside these regions that stays at the center keeps its bucket name, regardless of changes of the center's other members.
This proves the incidence bound and the stated persistence of untouched descriptions.
\end{proof}

\Needspace{12\baselineskip}
\section{Assembling a batch and forwarding its costs}\label{sec_assembly}
We prove Proposition~\ref{prop_step}.
To find the cost edits to send to the child, we may inspect many more records than we send.
We first bound the number of records that actually change in the child.
This count uses only the domination inequality~\eqref{eq_dom} and the description of the surviving links.

\subsection{Intersections of two partitions}
Compare the two states immediately before and after the incoming batch.
In each state, group the parent items according to the child item to which they map.
For each child item the union of the point buckets in its group is the bucket of the child item.
In this section we identify a child bucket by the name of its child item.
Use $r$ and $w$ for the numbers of structural and cost edits in the incoming batch.
Let $r'$ count the structural edits sent to the child, counting both deletion and insertion when a child link is replaced.
Require every surviving child link to have the persistence properties in Lemma~\ref{lem_compare}.
These include the identities of the parent incidences represented at both ends.
Retire and reinsert any link whose description changes.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem_forward}
The cost changes needed by the child number at most
\begin{equation}\label{eq_forward}
                         O\bigl(w+D(r+r')\bigr).
\end{equation}
We assume~\eqref{eq_dom} before and after the incoming batch.
The bound is independent of the intermediate partitions visited when undoing and applying refinements.
\end{lemma}
\begin{proof}
Consider first a cost edit to an edge of $G$ at the parent level.
The edge has at most one representation in the old child and one in the new child.
If the endpoints belong to different child buckets, the child stores an explicit record.
If both endpoints are inside a surviving child link, the child receives a single insertion or deletion for that link.
If both endpoints belong to the same child vertex bucket, they always have equal labels, so the edge costs zero.
For a new child link we supply the final root pointer, which already accounts for all internal edges.
This accounts for $O(w)$ operations.

For the other edges, charge explicit parent costs incident to inserted or deleted parent items to their incidences, using~\eqref{eq_dom} separately in the two states.
This costs $O(D r)$, since each edited link interior has degree two and inserting or deleting a vertex requires editing all its incidences.
We can now restrict attention to unchanged explicit parent edges on items present at both times.
Edges internal to a single parent item cannot be separated by grouping items.

For distinct child bucket names $a,b$ let $I_{ab}$ consist of the parent items present in both states that are assigned to $a$ before the comparison and to $b$ afterwards.
Consider an unchanged explicit parent edge of $G$ whose explicit record in the child changes, appears or disappears.
At least one endpoint belongs to a set $I_{ab}$ with $a \ne b$, since otherwise both endpoint addresses would be unchanged.
The endpoints lie in different child buckets in at least one of the two states, since the edge has an explicit record in that state.
The other endpoint therefore cannot also belong to $I_{ab}$.
Thus the edge crosses the set of points $P(I_{ab})$.
There are no additional internal edits from such edges in surviving child links, because those links have unchanged interior items and addresses.

To bound the number of these edges, apply~\eqref{eq_dom} in the old state to each moved set $I_{ab}$ and sum over all $a \ne b$.
It remains to count the parent incidences crossing the sets $I_{ab}$.
Consider an old incidence of $\bar H$ with one end in $I_{ab}$ and the other outside it.
If the incidence persists, the other item was outside $a$ or is now outside $b$, since otherwise it too would belong to $I_{ab}$.
Thus the incidence crosses child buckets before or after the update.
At an unchanged child link, every represented crossing incidence joins the same named buckets in both states.
Such an incidence cannot have a moved endpoint.
A new, retired or replaced child link accounts for at most four crossing parent incidences in its state.
Disappearing parent incidences cost $O(r)$, and the moved sets are disjoint, so
\begin{equation}
     \sum_{a\ne b}\bigl|\dd_{\bar H_{\rm old}}(I_{ab})\bigr|=O(r+r').
\end{equation}
Multiplying by $D$ proves~\eqref{eq_forward}.
\end{proof}

\subsection{Construction and comparison of snapshots}
For $Q\le S^3$ use Lemma~\ref{lem_local} as described at the end of Section~\ref{sec_cost}.
Assume now that $Q>S^3$.

\paragraph{Constructing the snapshots.}
For a full construction apply~\eqref{eq_static} to all vertices of the guide.
For a refinement collect the structural edits between the two snapshot times.
Cancel insertions followed by deletions within that interval.
For example, if a link is inserted and then deleted during the interval, omit the link from the new description.
Apply Lemma~\ref{lem_prune} once to the remaining edits.
Update the adjacency dictionaries and cluster data and shorten the guide as in Section~\ref{sec_center}.
As there are at most $h$ refinements the slack stays at most $F$.
Their lengths sum to at most $Q/S$.
The number of links between clusters is initially at most $R^{O(1)} Q/S$ and increases in total by at most another $R^{O(1)} Q/S$.
The child is connected and its size is therefore bounded by
\begin{equation}\label{eq_size}
                O(1+R^{O(1)}Q/S) \le R^{O(1)} Q/S \le Q/\sqrt S .
\end{equation}
The last inequality uses $R^{O(1)}=S^{o(1)}$.
Section~\ref{sec_short} gives the child parameter $2D$.
The local minimum of Lemma~\ref{lem_local} and the answer of the child together give a valid answer by Section~\ref{sec_center}.

A full structural construction costs $S^{O(1)}Q$, since we may even use the bounded searches of Section~\ref{sec_center} at every vertex.
Each refinement takes $S^{O(1)}$ work per structural edit in the interval by Lemma~\ref{lem_compare}.
Store the maps from immediate items to child items, the ordered link descriptions and the incidences at their ends.
Log structural dictionary changes for reversal, or use persistent versions.
Maintain the live costs separately.
At initialization the explicit child list is obtained by mapping the parent list through the partition.
Build links by Lemma~\ref{lem_link} and the local answers by Lemma~\ref{lem_local}.
These constructions have polynomial cost, even if performed for every initial guide.

\paragraph{Changing a suffix.}
Suppose the lists of snapshots before and after a batch have a common initial construction.
Undo the old refinements after their longest common prefix, then apply the new refinements following that prefix.
Collect the changes recorded in both directions.
Recall that $u$ is the sum of the lengths of all refinements undone or applied, so $r \le u$.
By Lemma~\ref{lem_compare}, the number $r'$ of structural edits sent to the child is at most $R^{O(1)}u$.
Replace a link touched by any intermediate structural change to its description even if it returns to its former description.
Use a map from saved names to live names.
Give newly exposed objects fresh live names, including when a previously retired name occurs in a saved state.
If a vertex disappears and is restored, this rule also replaces each incident link, which already occurs in the change log.
Thus every unchanged link satisfies the hypotheses of Lemma~\ref{lem_forward}.
Since $r\le u$, that lemma gives $w'\le R^{O(1)}Du+O(w)$, proving~\eqref{eq_pass}.

\paragraph{Finding the cost changes.}
List each parent item that moved to another child bucket, appeared or disappeared during the comparison.
Remove duplicate names from the list.
The sum of the degrees of the listed items immediately before and after the incoming batch is $S^{O(1)}u$.
To see this, for an item present in the old state follow its lifetime up to its first recorded change.
Charge its degree there to Lemma~\ref{lem_compare}, and the difference in its degree to intervening incidences edited at that item.
Do the same backwards from the new state.
Every intervening incidence edit is charged a bounded number of times since we first remove duplicates.
This argument also covers an item temporarily absent during the comparison.
The number of listed items is within the same bound, including isolated vertices.

Read the explicit cost lists at these items in the two actual states, and include the $w$ incoming changes.
By~\eqref{eq_dom} this takes $D S^{O(1)}u + O(w)$ record visits up to dictionary factors.
Compare the old and new child records with the same edge name.
Delete the old record and insert the new one if the child addresses differ.
Delete records that cease to be explicit and insert records that become explicit.
Build replaced links directly from the final data by~\eqref{eq_link}, including any newly internal edges.
For a surviving input link with changed costs use its old and final roots without pins and the signed address changes.
A link passed through unchanged simply shares the final root.
Update each persistent enclosing structure and each private copy once from its own old root.
Never apply an edit again to a root that already includes it.
The same individual unit edit is passed through a surviving link as a single operation even if it has several effects on the private data structures.
An edit with both endpoints in the same child vertex bucket requires no change to the child costs because the endpoints always receive the same label.
An edit of a parent edge between different items may also induce a pin or an interval change in a local answer, already covered by~\eqref{eq_local}.
For positions at a vertex a record needs only that position and the edge identifier.
Finer addresses are retained at the level where they are needed.
Use old records for removals and final records for additions.
Process deletions before insertions.
In particular, when deleting a disagreement cost whose two endpoints depend on different lists, the corresponding matrix term is still present, as required by Lemma~\ref{lem_axes}.
Only the states before and after the batch supply costs, even if the structural comparison visited several intermediate snapshots.
This proves~\eqref{eq_work}, using the bound $O(B+1)$ on the immediate size of every rebuilt link and Lemmas~\ref{lem_link} and~\ref{lem_local}.

\paragraph{Full replacement.}
Retire all vertices and links of the old child guide and insert those of the new child guide in one batch.
Include the final cost structures for every new link in this batch.
By~\eqref{eq_size} this costs $R^{O(1)}Q/S$ child structural edits.
The two explicit lists have size at most $O(D)$ times their respective child sizes, by~\eqref{eq_dom} with $2D$.
This proves~\eqref{eq_pass} with $Q/S$ in place of $u$.
A full scan at the parent, including reconstruction of the new link roots, costs at most~\eqref{eq_work} with $Q+r$ in place of $u$.
The old and new lists of refinements add only $S^{O(1)} Q$ structural work.
The child processes this batch using its existing recursive search instance.

All choices of partition, marks, names and orientations depend only on the incoming history and the list of snapshot times.
The cost edits transmitted are computed before reading the child's answer.
This proves Proposition~\ref{prop_step}, completing the proof of Theorem~\ref{thm_main}.

\appendix
\Needspace{12\baselineskip}
\section{A local implementation of a pruning batch}\label{sec_flow}
Here we detail the single-batch version of the flow argument of Saranurak and Wang \cite{sw} and Goranci et al.\ \cite[Lemma 3.2 and Theorem 6.1]{grst}.
We can afford an extra polynomial factor in $1/\phi$.
The details also give a way to obtain the static partition directly from ordinary expander decomposition.

\paragraph{Flow calculation.}
Take a fixed graph with vertex set $V$ and positive integer degrees $d(x)$, counting each auxiliary loop once.
For $X \subseteq V$ write $\nu(X) = \sum_{x \in X} d(x)$ for the volume of $X$ in this graph.
For disjoint vertex sets $X,Y$, let $E(X,Y)$ be the multiset of edges between $X$ and $Y$.
Give each nonloop edge integer capacity $k \ge 1$ in either direction and each vertex $x$ sink capacity $d(x)$.
Supply nonnegative integer amounts $\Delta(x)$ of total $L$, given by a list of the positive entries.
We seek a set $P$ of vertices to remove so that the remaining vertices can absorb their original supplies and an extra $k$ units at each remaining endpoint of an edge to $P$.
We can find a set $P$ satisfying
\begin{equation}\label{eq_removed}
          \nu(P) \le 2L,\qquad k |E(P,A)| \le L,\qquad A = V \setminus P ,
\end{equation}
such that the supplies
\begin{equation}
          \Delta_A(x) = \Delta(x) + k |E(\{x\},P)|\qquad (x \in A)
\end{equation}
can be absorbed in $A$ using its internal edges and the original sink capacities.
We need only $k^{O(1)} \ell^{O(1)} L$ work with degree and adjacency access when the input size and capacities are polynomial in $n$.
Zero supply requires no work.

Initially set $P = \varnothing$ and $A = V$.
Give every edge zero flow and every vertex label zero.
The mass at a vertex $x \in A$ is its current supply $\Delta_A(x)$ plus its net inflow along edges of $A$.
The \emph{excess} at $x$ is $\max\{0,\text{mass at }x - d(x)\}$.
Use the push and relabel algorithm of \cite{gt} with a height limit $h_*$ of order $k\log(2n)$.
Choose the implicit constant large enough for the polynomial bound on the volume.
A directed edge is \emph{residual} if more flow can be sent in its direction.
Its residual capacity is the maximum additional amount that can be sent.
At a vertex $x$ with mass above $d(x)$ and label below $h_*$, push on a residual edge to a vertex one label lower if possible.
Push the smaller of the excess and the residual capacity.
If there is no such residual edge, increase the label of $x$ by one.
A residual edge goes to a vertex at most one label lower.
A vertex of positive label always retains at least its sink capacity.
When no such operation is possible and excess remains at height $h_*$, remove vertices as follows.

Let $D_i$ be the set of vertices in $A$ of label at least $i$.
For some $2 \le i \le h_*$ we have
\begin{equation}
                 \nu(D_{i-1}\setminus D_i) \le \nu(D_i)/(4k).
\end{equation}
Otherwise, starting with $\nu(D_{h_*}) \ge 1$, the growth factor $1 + 1/(4k)$ would give $\nu(D_1) > \nu(V)$.
Put $D_* = D_i$ for such an index $i$.
For any $X \subseteq A$ write $\Delta_A(X) = \sum_{x \in X}\Delta_A(x)$.
All edges leaving $D_*$ in $A$ carry $k$ units outwards except possibly those ending in $D_{i-1}\setminus D_i$.
There are at most $\nu(D_*)/(4k)$ exceptions, each losing at most $2k$ units from this estimate.
All vertices of $D_*$ hold at least their sink capacities.
It follows that
\begin{equation}
          \Delta_A(D_*) \ge \nu(D_*)/2 + k |E(D_*,A \setminus D_*)|.
\end{equation}
Move all vertices of $D_*$ from $A$ to $P$.
Keep the flow on edges whose endpoints both remain in $A$, and recompute the supplies $\Delta_A$ using the enlarged set $P$.
No remaining vertex loses mass, since the increase in supply on a lost edge is at least the lost inflow.
The total supply on $A$ decreases by at least $\nu(D_*)/2$.
Thus the total volume removed is at most $2L$, and $k |E(P,A)|$ is at most the remaining total supply, which is at most $L$.
Continue until all excess is absorbed.
This proves~\eqref{eq_removed} and feasibility.

Initially store only the positive supplies.
Create the flow and label records for a vertex when the algorithm first visits the vertex, using zero as the default flow and label.
Only vertices holding at least their sink capacities need a scan of their adjacency lists.
The total degree of vertices that ever have positive label is at most $3L$, counting those removed and those still present, by~\eqref{eq_removed} and the remaining mass bound.
A vertex on which we start scanning with label zero has no lower neighbor and immediately takes a positive label.
Each adjacency list needs at most one scan per label, keeping the pointer on an admissible edge until it saturates or ceases to be admissible.
An edge passed over cannot become admissible at the same label, since a reverse push can only come from a higher label.
The total number of integral pushes on an edge is $O(k(h_*+1))$, since a reversal of direction requires a label increase and one direction can send at most $2k$ units before reversal.
Store lists and degree sums at the positive labels.
Finding and removing $D_*$ costs $O(h_*+\nu(D_*))$ operations apart from dictionary lookups.
This proves the work bound and explains how to start a new flow calculation without initializing an array over the whole graph.

\paragraph{Application to Lemma~\ref{lem_prune}.}
Recall that $r_C$ counts the edits of links incident to the old cluster $C$ and $f$ is the slack in~\eqref{eq_exp}.
Start with $H[C]$ before the batch and add $a = \alpha/\phi$ loops for each exterior incidence as in Section~\ref{sec_partition}.
Put $\beta = \phi/f$.
Take $k = 2/\beta$ and add $8/\beta$ units of supply for each edited endpoint in $C$.
These quantities are integers.
Then $L \le 16r_C/\beta$.
Take the removed set $P$ of~\eqref{eq_removed} as $P_C$.
Its old weight is $\phi \nu(P_C) \le 2\phi L \le 32 f r_C$.
At most $L/k \le 8r_C$ old links join $P_C$ to $C \setminus P_C$.

Let the remainder be $C \setminus P_C$.
Among the two sides of a cut of the remainder, choose a side $X$ of smaller volume measured by the old padded degrees.
Let $b$ count old links from $X$ to $P_C$, let $s$ count old links from $X$ to the rest of the remainder, and let $t$ count edited incidences in $X$.
Expansion in the old graph and the flow bound on $X$ give
\begin{equation}\label{eq_flow}
                 \beta \nu(X) \le b+s,\qquad
                 2b+8t \le \beta \nu(X)+2s .
\end{equation}
For the first inequality $\nu(X)$ is at most half the volume of $C$.
For the second, the supply in $X$ is at most its sink capacity plus the capacity to the rest of the remainder.
Thus $b+8t \le 3s$.
The number of links crossing from $X$ to the rest of the remainder after the batch is at least $s-t \ge 5s/8$.
The new padded volume $\nu'(X)$ is at most $\nu(X)+a(b+t)$, since each surviving old link to $P_C$ now contributes $a$ instead of one and each new incidence contributes at most $a$.
As $\beta a \le 1$, we have $\beta \nu'(X) \le 7s$.
This proves conductance at least $\beta/38$ with room to spare, even if $X$ is no longer the smaller side.
The zero-degree cases are removed as in Lemma~\ref{lem_prune}.

\clearpage
\section{Obtaining the static partition from ordinary expanders}\label{sec_static}
For completeness we give a second derivation of the particular bound~\eqref{eq_static} of \cite{grst}.
It uses only ordinary deterministic expander decomposition \cite[Corollary 6.1]{cgl} and the preceding flow calculation.
It avoids any need to amplify a success probability stated in terms of the size of a small cluster.

We partition a set $A$ of guide vertices.
Recall that $\phi = 1/S$, $\alpha = 1/R$ and $a = \alpha/\phi$.
In the graph $H[A]$ add $a$ auxiliary loops at each vertex for each incident link leaving $A$.
Each loop counts once in the degree.
The padded volume of this call is $Z = \vol_{H[A]}(A) + a\out_A(A)$.
Output each vertex of $A$ isolated in $H$ as a singleton cluster.
Replace each auxiliary loop by an edge to a fresh leaf for this call.
The total volume is now at most $2Z$.
Parallel edges are allowed by the convention of \cite[Section 2]{cgl}.
Choose $\Gamma = 2^{\lceil \ell^{17/24}\rceil}$ and apply \cite[Corollary 6.1]{cgl} with error parameter $\Gamma\phi$ and its integer parameter of order $(\log(2+m_*))^{1/3}$, where $m_*$ is the number of edges in this call.
The conductance loss is at most $2^{O(\ell^{2/3}\log(2\ell))} = o(\Gamma)$.
We get induced parts of conductance at least $\beta = 8\phi$, cutting $K \le 2\Gamma\phi Z$ edges, in $S^{O(1)} Z$ time.
Fixed small input sizes may be treated component by component.

In each part discard every added leaf that has lost its neighbor and output each isolated original vertex as a singleton.
For each added leaf still joined to its original neighbor, remove the leaf and replace the leaf edge by one loop at that neighbor.
This preserves the conductance lower bound since a cut can be extended by putting each leaf on its neighbor's side, which only increases the volumes.
For each remaining original vertex $x$, let $q(x)$ be the number of additional loops needed to account for incidences now outside the part.
Count one per detached leaf and $a$ per original link newly cut at $x$.
Let $q(X) = \sum_{x \in X} q(x)$ for a set of remaining original vertices.
Let $Y$ be the sum of these additional loop counts over all parts.
Each cut edge incident to an added leaf contributes at most one and each cut original link contributes at most $2a$, so $Y \le (2a+1)K$.

In each part apply the flow calculation of Appendix~\ref{sec_flow} before adding the missing loops.
Use capacity $k = 2/\beta$ and supply $q(x)$ at vertex $x$.
Output each nonempty remainder as a cluster.
For each part with a nonempty removed set, make a separate recursive call on that set.

To check the expansion of a remainder, choose a cut of the remainder.
Measure both sides using the degrees in the part before adding the missing loops or removing any vertices.
Let $X$ be a side of minimum volume in this cut and denote its volume by $\nu(X)$.
Let $b$ count the links from $X$ to the removed set in this part and $s$ the links from $X$ to the rest of the remainder.
The two inequalities are now $\beta \nu(X) \le b+s$ and $2b+\beta q(X) \le \beta \nu(X)+2s$, so $b+\beta q(X) \le 3s$.
The padded volume of $X$ in the remainder is at most $\nu(X)+ab+q(X)$.
Since $\beta a \le 1$, the product of the padded volume of $X$ with $\beta$ is at most $7s$.
Thus the remainder satisfies~\eqref{eq_exp} with slack one.
The statement also holds for singleton output clusters.

Summed over the parts, the removed sets have total volume at most $2Y$ before adding the missing loops, by~\eqref{eq_removed}.
The links joining removed vertices to vertices retained in the same part form the new frontier.
There are at most $Y/k = \beta Y/2$ such links.
The total padded volume of the recursive inputs is at most
\begin{equation}
                   2Y + Y + a\beta Y/2 = O(aK) = O(\Gamma\alpha Z) \le Z/2 .
\end{equation}
The number of original links cut in this call before recursion is at most $K + \beta Y/2 = O(\Gamma\phi Z)$.
Summing the geometric series gives $S^{O(1)} Z$ work and $O(\Gamma\phi Z)$ newly cut links over all calls.
For the initial input $A$ of~\eqref{eq_static}, recall that $m = \vol_H(A)$ and the initial number of exterior incidences is $\out_A(A)$.
Thus the initial padded volume is at most $m + a\out_A(A)$.
Each newly cut link contributes two exterior incidences to the final sum in~\eqref{eq_static}.
Adding the initial $\out_A(A)$ incidences gives the asserted boundary bound, since $\Gamma \phi a = \Gamma \alpha \le 1$ for large $n$.
Including the work on isolated vertices gives the asserted time bound.

\end{document}